\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Iwasawa recovery from a single weight class},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\tr}{\mathsf t}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\GL}{\operatorname{GL}}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Recovery from a single weight class]{Iwasawa recovery from a single weight class of an Ap\'ery transfer}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\subjclass[2020]{Primary 11S40, 11B83. Secondary 39A06, 11S80}
\keywords{Ap\'ery-like recurrence, Iwasawa series, difference equation, Volkenborn integral}
\begin{abstract}
How much of an Apéry transfer survives if we retain a single residue
class of Taylor degrees in just its upper right entry? Assuming the
analytic transfer identities for the sporadic recurrences, we
recover the row and the entire matrix from any complete tail of
that class, with the ramified pair $(\eta,5)$ excluded. The
reconstruction uses translations and applies even when the retained
coefficients fail to be moments. For distinct residual unit roots
an isometric triangular inversion of a logarithmic derivative
recovers Volkenborn averages. A conductor shift then gives finite
jets of the Kubota--Leopoldt branches for prescribed primitive
nontrivial characters of conductor prime to $p$. We also give a
converse expansion with a truncation bound, a rational source for
the triangular row and a first transition law for digit counts at
increasing precision. For row D at five the two first-row series
in the coordinate $z=5y$ have radius one. Their quotient has five
simple poles on the circle of radius $5^{-1/5}$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
In a shifted Apéry recurrence, evaluation at shift zero gives the
holomorphic coefficients and differentiation gives the logarithmic
correction \cite{PM}. The transfer that compares two heights acts
on adjacent recurrence terms. Its upper right entry measures the
contribution of the preceding term to the next height. For the
triangular row this is where a quartic $p$-adic $L$-value first
appears.

The order of the inverse operations matters. Formulas for $p$-adic $L$-values in terms of residue sums \cite{Washington,Zhao} start with a specified character. Frobenius calculations for hypergeometric equations \cite{Kedlaya,AH} start with a specified equation. From the restricted Taylor data neither the rational step nor a choice of conductor is initially supplied. We first recover the step, then extract averages and finally impose a character. This order also locates the extra hypotheses needed for the inversion of the averages.

Imagine discarding the quartic coefficient itself, along with all
other coefficients below a prescribed cutoff. Of the remaining
degrees keep only those in one class modulo $p-1$, possibly a class
that never contained four. Can we recover the missing period?
For an arbitrary analytic function the discarded coefficients
could be assigned freely. The transfer is constrained by the fact
that advancing an index by one before dilation has the same effect
as advancing by $p$ after dilation.

We exploit this constraint twice. Translations first reconstruct
the matrix. When the two residual unit roots are distinct, a logarithmic
derivative in a suitable basis then separates the arithmetic
averages used for interpolation. At a coalescence the denominator
of the recovered rational step plays this role. One
must distinguish the derivative of the shifted recurrence that
produces its logarithmic companion from the logarithmic derivative
of a scalar factor used in this inversion. They operate on
different functions and answer different questions.

Write $v_p(p)=1$, $v_p(0)=+\infty$, and $e_1,e_2$ for the standard
columns. For a scalar or matrix series $[z^m]$ denotes coefficient
extraction. Throughout $p\ge5$ is prime. We recall the complete
list from \cite{I,VI}.
For each row of Table~\ref{rows}, take the integers $e,a_0,b_0,c,d,\kappa$ from
the table and put
\[
 Q(y)=(2y+1)^{e-2}\big(a_0y(y+1)+b_0\big),\qquad D(y)=cy^e+d y,
 \qquad a=2^{e-2}a_0,\qquad \Delta=a^2-4c.
\]
Thus $a$ is the leading coefficient of $Q$. The row sequence $u_n$
and its companion matrix $L$ are given by
\begin{align*}
 u_{-1}&=0,\quad u_0=1,\qquad
 (n+1)^e u_{n+1}=Q(n)u_n-D(n)u_{n-1}\quad(n\ge0),\\
 L(y)&=\begin{pmatrix}
 Q(y)/(y+1)^e&-D(y)/(y+1)^e\\
 1&0
 \end{pmatrix}.
\end{align*}
A row and a prime form a \emph{good pair} if $p\ge5$ and
$p\nmid c\Delta$. In particular the roots $\rho_1,\rho_2$ of
$X^2-aX+c$ are units with unit difference in the unramified
splitting field. We use its valuation ring $\mathcal V$, Frobenius
$\varphi$ and the exponents $\lambda_i$ of Section~\ref{inverse}.
\begin{table}[ht]
\caption{Step parameters and primes outside the good range $p\ge5$. The entries
$a,c$ determine the discriminant.}\label{rows}
\centering\small
\begin{tabular}{@{}lrrrrrrrrl@{}}\toprule
Row&$e$&$a_0$&$b_0$&$a$&$c$&$d$&$\kappa$&$\Delta$&Excluded\\\midrule
A&2&7&2&7&$-8$&0&0&81&\\
B&2&9&3&9&27&0&0&$-27$&\\
C&2&10&3&10&9&0&0&64&\\
D&2&11&3&11&$-1$&0&0&125&5\\
E&2&12&4&12&32&0&0&16&\\
F&2&17&6&17&72&0&0&1&\\
$(\gamma)$&3&17&5&34&1&0&0&1152&\\
$(\alpha)$&3&10&4&20&64&0&0&144&\\
$(\delta)$&3&7&3&14&81&0&0&$-128$&\\
$(\varepsilon)$&3&12&4&24&16&0&0&512&\\
$(\eta)$&3&11&5&22&125&0&0&$-16$&5\\
$(\zeta)$&3&9&3&18&$-27$&0&0&432&\\
$s_7$&3&13&4&26&$-27$&3&3&784&7\\
$s_{10}$&3&6&2&12&$-64$&4&4&400&5\\
$s_{18}$&3&14&6&28&192&$-12$&4&16&\\\bottomrule
\end{tabular}
\end{table}
For the twelve homogeneous rows ($d=0$), put $G(y)=I_2$ and
$K(y)=L(y)$. For the three Cooper rows ($d\ne0$), one has
$e=3$, $c=-d\kappa^2$ and $D(y)=dy(1-\kappa^2y^2)$. Put
$f(y)=1-\kappa y$ and $G(y)=\diag(1,f(y)/y)$. The balanced step is
\[
 K(y)=G(y+1)L(y)G(y)^{-1}
 =\begin{pmatrix}
 Q(y)/(y+1)^3&-dy^2(1+\kappa y)/(y+1)^3\\
 f(y+1)/(y+1)&0
 \end{pmatrix}.
\]
Here $K(y)$ denotes a matrix throughout the section. Define
\[
 M_j(z)=L(z+j-1)\cdots L(z),\quad M_0=I.
\]
All identities involving these changes of basis are meromorphic.
For $n\ge1$ let $X(n)=G(n)(u_n,u_{n-1})^\tr$. In the homogeneous
rows let $\chi$ be the unique sign congruent to $u_{p-1}$ modulo
$p$, whose existence follows from \cite[Section~2]{I}. For
$s_7,s_{10},s_{18}$ take respectively $1,1,(\frac{-3}{p})$,
where the last expression is the Legendre symbol. Set
$T_0=\diag(1,\chi)$.
Write $R(y)=D(y)$ for the recurrence polynomial and
$K_p(z)=K(z+p-1)\cdots K(z)$. From \cite{I} take the transfer
$T\in\GL_2(\Qp\langle y\rangle)$ satisfying $T(n)X(n)=X(pn)$,
$T(0)=T_0$ and $T(y+1)K(y)=K_p(py)T(y)$, for all pairs except
$(\eta,5)$. Here restricted series have coefficients tending to zero.
We use the reflection $T(y)=\det T(y)J T(-y)J^{-1}$ with
$J=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$
if $d=0$, and $J=\left(\begin{smallmatrix}0&-d\\1&0\end{smallmatrix}\right)$
otherwise. Put $B_m=p^{-m}[y^m]T_{12}(y)$.
\subsection{Main results}

We ask how much of the transfer is determined by one residue class of Taylor coefficients after a finite initial segment is discarded.

\begin{introtheorem}[Raw recovery]\label{mainraw}
For each analytic pair above, each integer $N\ge0$ and any class
$b\bmod(p-1)$, one can recover the row within the table and $T$
by rational linear combinations of integral translates of
\[
 \sum_{\substack{m\ge N\\m\equiv b\bmod(p-1)}} B_m(py)^m .
\]
For a known row and all coefficients of $T_{12}$ it suffices to
use shifts $0,1,2,3$. See Sections~\ref{raw}--\ref{single}.
\end{introtheorem}
The input in Theorem~\ref{mainraw} is a restricted analytic
function. We know the cutoff and the class, and we are given every
coefficient of the tail. In particular the theorem allows us to
delete any finite prefix but prescribes no finite truncation that
would determine an arbitrary tail. Remark~\ref{loss} gives
finite losses when the required output is a finite jet.
Integral translates allow all
of $\Zp$. For the next assertion
let $s$ be either nonzero scalar entry in the normalized frame
$F(py)^{-1}T(y)E(y)$ of \cite{VI}, specified in Section~\ref{inverse}.
Put $\Theta=y\,d/dy$ and $b_m=p\lim_h p^{-h}\sum_{0<x<p^h,\ p\nmid x}x^{-m}$.
\begin{introtheorem}[Inversion]\label{maininv}
For every good pair and any $M\ge2$, the map on bounded sequences
specified by the frame kernel in \eqref{forw} is an isometric
isomorphism. On the transfer it sends
\[
 (b_m)_{m\ge M}\ \longmapsto\
 \big((-1)^{m-1}p^{-m}[y^m](\Theta s)/s\big)_{m\ge M}.
\]
The explicit inverse and precision bound are in Theorem~\ref{inv}.
\end{introtheorem}
\begin{introtheorem}[Character recovery]\label{mainbranches}
For the input of Theorem~\ref{mainraw}, a primitive nontrivial
character $\theta$ of conductor $f$ prime to $p$, and $b\ge1$
with $\theta(-1)=(-1)^{1-b}$, one recovers every finite jet of the
integral power series interpolating
\[
 (1+p)^{-i}-1\longmapsto L_p(b+(p-1)i,\theta\omega_p^{1-b})
 \quad(i\ge0),
\]
where $\omega_p$ is Teichm\"uller. See Section~\ref{branch}.
The character and conductor are supplied parameters.
\end{introtheorem}
\begin{introtheorem}[Forward periods]\label{mainperiod}
For every good pair the frame data, $T_0$ and untwisted averages
give a series for every $[z^n]T(z/p)$. For absolute precision $p^h$
the convolution in Theorem~\ref{assembly} needs only
\[
 0\le k\le\left\lfloor (h+n)(p-1)/(p-2)\right\rfloor .
\]
\end{introtheorem}
An inverse on a class is compatible with failure of moment
interpolation on that class. It uses translations and the recurrence,
which mix coefficients. The single-entry theorem strengthens the
observation part of \cite{V}. The inverse is different from identifying
a separate hypergeometric block in \cite{IV}. Its normalization depends
on the step. The forward formula retains that dependence.
\begin{introtheorem}[Sharp radii at the remaining coalescence]
In row D at $p=5$ put $(A_*(z),B(z))=(1,0)T(z/5)$.
The entries have common optimal denominator five. In the
coordinate $z$, writing $R$ for Taylor radius,
\[
 R(A_*)=R(B)=1,\qquad R(B/A_*)=5^{-1/5}.
\]
The five poles on this last circle are simple and conjugate.
Each generates a totally ramified extension of degree five.
\end{introtheorem}
Theorems~\ref{co:dproj} and~\ref{co:dsharp} prove the two
assertions in different ways. The projective result uses the
degree-five coefficients. The individual radii require a
cubic moment reduction and the global shift identity.

\section{Proof strategy and dependencies}
An observation of one residue class forgets most of the Taylor coefficients. Translation has a compensating effect. It mixes the degrees while preserving the difference equation for each rotated summand. We isolate one simple component first and then use four translates to recover its entries. Removing a polynomial at the start has no effect on this method because a finite difference kills it. This last statement concerns an entire tail on a disc. A finite list of its values requires a separate precision argument.

There are two subsequent uses of the recovered matrix. At a good pair the logarithmic frame computes a sequence of averages. The conductor shift converts those averages to characters. At a coalescence the denominator argument avoids division by the eigenvalue difference. The formula for the integral series in Section~\ref{branch} keeps the conductor inside the weight variable. Its Taylor coefficients therefore encode the same normalization as the values at the interpolation points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Transfer and shift}\\[-1pt]\cite{I,VI}};
\node[box] (n2) at (1,0) {\textbf{Isolated orbit}\\[-1pt]Lemma~\ref{orbit}};
\node[box] (n3) at (2,0) {\textbf{Simplicity}\\[-1pt]Lemma~\ref{simple}};
\node[box] (n4) at (0,1) {\textbf{Four translates}\\[-1pt]Proposition~\ref{four}};
\node[R] (n5) at (1,1) {\textbf{One class and its tail}\\[-1pt]Theorem~\ref{sep}};
\node[I] (n6) at (2,1) {\textbf{Frame at good pairs}\\[-1pt]\cite{VI}};
\node[S] (n7) at (0,2) {\textbf{Coalescences}\\[-1pt]Section~\ref{branch}};
\node[box] (n8) at (1,2) {\textbf{Logarithmic inverse}\\[-1pt]Theorem~\ref{inv}};
\node[R] (n9) at (2,2) {\textbf{Forward calculation}\\[-1pt]Theorem~\ref{assembly}};
\node[I] (n10) at (0,3) {\textbf{Interpolation}\\[-1pt]Section~\ref{branch}};
\node[box] (n11) at (1,3) {\textbf{Conductor shift}\\[-1pt]Theorem~\ref{conduct}};
\node[R] (n12) at (2,3) {\textbf{Branch coefficients}\\[-1pt]Corollary~\ref{jet}};
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n2) -- (n4);
\draw[arrow] (n2) -- (n3);
\draw[arrow] (n3) -- (n5);
\draw[arrow] (n4) -- (n5);
\draw[arrow] (n5) -- (n7);
\draw[arrow] (n5) -- (n8);
\draw[arrow] (n6) -- (n8);
\draw[arrow] (n8) -- (n9);
\draw[arrow] (n8) -- (n11);
\draw[arrow] (n11) -- (n12);
\draw[arrow] (n10) -- (n11);
\end{tikzpicture}
\caption{The observation argument precedes the choice of inversion. Sections~8 and~9 compare integral replacements and a rational construction. Sections~10 and~11 treat the coalescences and digit transition separately. At a coalescence Section~\ref{branch} uses the denominator of \cite{V} independently of the good-pair frame.}\label{route:VII}\end{figure}

The remaining sections give separate applications. \cite{II} supplies
the triangular period comparisons in Section~\ref{fifth:sec}, \cite{I}
the local summation models in Section~\ref{co:sec}, and \cite{III}
the digit matrices in Section~\ref{dig:section}.
\section{Recovery from a single entry}\label{raw}
We prove the first assertion with rational functions only. A simple argument
with three points of the projective line will also explain why a fourth
observation suffices. Use the unbalanced matrix $Z=G(py)^{-1}T(y)G(y)$.
Its upper right entry is
$Z_{12}(y)=g(y)T_{12}(y)$ where $g=G_{22}$. Let
$P(y)=M_p(py)$ and let $\sigma$ act by $y\mapsto y+1$. Then
$\sigma Z=PZL^{-1}$. Put $\Omega=\overline{\Q}_p$ and $F=\Omega(y)$.
All pole arguments below take place in $F$.

\begin{lemma}[One isolated singular orbit]\label{orbit}
There is no $U\in\GL_2(F)$ for which $\sigma U$ is proportional to
$PUL^{-1}$.
\end{lemma}
\begin{proof}
We use the local invariant of \cite[\S2]{V},
$s_x(H)=\ord_x\det H-2\min_{i,j}\ord_x H_{ij}$.
It is unchanged by scalar factors. Multiplication on either side by a
locally invertible matrix preserves the minimum by applying first the
matrix and then its inverse, and preserves determinant order.
Vanishing means that the matrix becomes locally invertible upon scaling
its minimum to zero. On the orbit $-1/p+\Z$, $L$ and its inverse are
regular because its exceptional points lie among $-1,0,\pm1/\kappa$,
omitting the last two when $d=0$. The nonintegral points of that list
have denominators prime to $p$. In $P$ all arguments on this orbit
are integers. They meet $-1,0$ only at $x=-1/p$. There the leading pole
of $L(py)$ has order $e$ and image spanned by $e_1$, because $R(-1)\ne0$.
The next factor sends $e_1$ to $(Q(0),1)^\tr$ and all remaining factors
are invertible. Thus $P$ has minimum order $-e$ and determinant order
$\ord_0 R-e$, giving $s_x(P)=e+\ord_0R>0$.
Away from $x$ the asserted proportionality propagates $s_y(U)$
unchanged along the orbit. Its finite support gives $s_x(U)=s_{x+1}(U)=0$
from the two ends. The equation at $x$ now gives a contradiction.
\end{proof}

\begin{proposition}[Four translates]\label{four}
For $0\le k\le3$ form the linear forms on $2$ by $2$ matrices
\[
 \ell_k(H)=e_1^\tr M_{pk}(py) H M_k(y)^{-1}e_2 .
\]
They are a basis over $F$. In particular with row-major vectorization
and observation matrix $O$ having rows $\ell_k$,
\begin{equation}\label{recoverraw}
 \operatorname{vec} Z(y)=O(y)^{-1}
   \big(g(y+k)T_{12}(y+k)\big)_{k=0}^3 .
\end{equation}
\end{proposition}
\begin{proof}
The eigenvalues of $L(\infty)$ have ratio $r\ne\pm1$: the table has
$a\ne0$, $c\ne0$ and $\Delta\ne0$ in characteristic zero. Also
$r^{2p}\ne1$ since the ratio has degree at most two over $\Q$, whereas
a primitive root of order $p$ or $2p$ has degree $p-1>2$.
Neither $e_1^\tr$ on the left nor $e_2$ on the right is an eigenvector,
by the nonzero upper right entry of $L(\infty)$. In the eigenbasis the
first three left directions are therefore distinct at infinity, and so
are the first three right directions. Distinctness there implies
distinctness over $F$.

For three conditions $\ell_k(H)=0$, $0\le k<3$, a nonzero rank-one
matrix would have to kill at least two different source lines or have
image in two distinct target lines. Both are impossible. At least one
nonzero solution exists by dimension. All such solutions are invertible
and differ by a scalar, since the ratio fixes three distinct lines
(a diagonal matrix in the first two directions fixing a third is scalar).
If all four conditions held for this $H$, then both $\sigma H$ and
$PHL^{-1}$ would solve the first three translated equations, by the
ordered product formula. This contradicts Lemma~\ref{orbit}.
Finally iteration of the shift gives $\ell_k(Z)=Z_{12}(y+k)$.
\end{proof}

\section{One class, with an arbitrary initial segment deleted}\label{single}
We extend the rotation argument in \cite[\S10]{VI}.
Its nonvanishing argument by itself does not provide an inverse.
Here we separate one entire simple component. All shifts below lie
in $\Zp$. Rational coefficients may have poles. Equalities involving
the transfer are meromorphic identities on the original closed disc.

\begin{lemma}[Simplicity in all fifteen rows]\label{simple}
Neither $C=L$ nor $C=P$ preserves a rational line or an unordered
pair of projective lines defined over $F$ under translation.
The four-dimensional system $H\mapsto PH L^{-1}$ is irreducible,
meaning that $C_4 W=\sigma W$ for its matrix $C_4$ forces
$W=0$ or $F^4$.
\end{lemma}
\begin{proof}
First let $Lv=m\sigma v$ with $v$ a primitive polynomial vector,
so its components have no common root. At any finite point $x$,
$\ord_xm$ is the minimum of the two orders of $Lv$. Thus poles
occur only at $-1$, with order $t\le e$. The inverse
\[
 L^{-1}=\begin{pmatrix}0&1\\-(y+1)^e/R&Q/R\end{pmatrix}
\]
is regular there, so the order there cannot be positive.
Similarly zeros occur only at roots of $R$ and have order at most
their multiplicity. For $D=\max\deg v_i$, invertibility at infinity
gives $m=\rho(1+\beta/y+O(y^{-2}))$, $\rho\ne0$.
Factoring $m$ yields
\[
 \beta=-t+(t_- -t_+)/\kappa
\]
for the Cooper rows with orders $t_\pm\in\{0,1\}$ at $\pm1/\kappa$,
and $\beta=-t$ otherwise.

Write $L=L_0+L_1/y+\cdots$ at infinity.
The first row of $L_1$ is $(-ea/2,ec)$ and its second row vanishes.
Comparing the two leading coefficients for $v=y^D(v_0+v_1/y+\cdots)$
gives $L_0v_0=\rho v_0$ and
$(L_0-\rho I)v_1+L_1v_0=\rho(\beta+D)v_0$.
Take $v_0=(1,\rho^{-1})^\tr$ after scaling and apply the left eigenvector
$(1,-c/\rho)$. Since $a=\rho+c/\rho$ and $\rho\ne c/\rho$, this gives
$\beta+D=(-ea/2+ec/\rho)/(\rho-c/\rho)=-e/2$.
For odd $e$ this is impossible, including the Cooper case, where
$|t_- -t_+|/\kappa\le1/3$ in the ordinary absolute value.
For $e=2$ the second row says $v_1(y)=m(y)v_2(y+1)$, now using
subscripts for components. Hence $v_2$ is nonzero and has a zero
of order at least $t$ at zero, whereas $D=t-1$.

Here is the uniqueness at infinity used twice below. For a matrix
$C$ regular and invertible at infinity with simple spectrum there,
and a nonzero integral step $b$, two invariant lines under that step
with the same limiting eigenline coincide. In an eigenbasis with
that limit first, their slopes $u,v$ lie in $x\Omega[[x]]$, $x=1/y$.
Subtracting the two fractional linear transformations gives
\[
 (u-v)(x/(1+bx))=\frac{\det C}{(C_{11}+C_{12}u)(C_{11}+C_{12}v)}(u-v)(x).
\]
The leading coefficient would be preserved on the left and multiplied by
a ratio different from one on the right. A $P$-invariant line, in
the variable $t=py$, gives a line $U(t)$ invariant under $M_p(t)$
with step $p$. The line $L(t-1)U(t-1)$ is invariant under the same
step by multiplying the ordered products. Their limits coincide since
$L_0$ fixes both eigenlines of $L_0^p$. Uniqueness would give an
$L$-invariant line, already excluded.

For a pair represented by a quadratic form, a repeated root is rational.
Otherwise its discriminant changes under translation by a square,
by taking determinants of the form transformation. Its orders have
constant parity on each infinite translation orbit, hence all are even.
Over $\Omega$ this makes the discriminant a square in $F$. The two
rational lines would have to be exchanged. Their limits would be
eigenlines of $C(\infty)^2$, each fixed by $C(\infty)$.
The limits therefore agree, contradicting the uniqueness argument for
the two-step product. The required spectra were checked in
Proposition~\ref{four}.

For the last assertion an invariant line in the matrix system would
give a matrix of rank one with invariant image, or an invertible one
forbidden by Lemma~\ref{orbit}. In dimension two the alternating
pairing identifies a dual with the original space tensored with the
inverse determinant. Thus the dual of the matrix system is a scalar
twist of itself, ruling out a three-dimensional subspace by annihilation.
A two-dimensional subspace yields a line in the exterior square of
$V\otimes W^\vee$ where $V,W$ carry $P,L$. The flip on the tensor
square is the product of the two individual flips. Its negative
eigenspace splits as
\[
 (\operatorname{Sym}^2 V\otimes\det W^\vee)
 \oplus(\det V\otimes\operatorname{Sym}^2 W^\vee).
\]
A nonzero projection of the line gives an invariant binary quadratic up
to scalar, using the same alternating pairing. This is the excluded pair.
\end{proof}
\begin{theorem}[Separation including row identification]\label{sep}
For $p\ge5$, omit $(\eta,5)$. Suppose only the table, $p$, the
class $b$ and a cutoff $N$ are specified. The following restricted
series determines the row and every entry of its transfer:
\[
 D(y)=\sum_{\substack{m\ge N\\m\equiv b\bmod(p-1)}}p^m B_m y^m .
\]
There are finite linear combinations of translates of $D$ over
$\overline{\Q}(y)$, in the chosen $p$-adic embedding, yielding
the entries of $Z$ for the true row and zero for each wrong candidate.
\end{theorem}
\begin{proof}
We work with the direct sum of formal systems for the candidates.
This avoids any assumption about independence of actual solutions
belonging to different rows. Put $X=\operatorname{vec}Z$ and
$f=(\det T)^{-1}$. Then $\sigma X=C_4X$ and
\[
 \sigma f=\beta f,\qquad
 \beta(y)=\det K(y)/\det K_p(py),\qquad \beta(\infty)=c^{1-p},
\]
where $K_p$ denotes the ordered balanced product.
For a translate by $d\in\Zp$, the rational row space with operation
$r\mapsto(\sigma r)C_4(y+d)$ is simple by taking annihilators in
Lemma~\ref{simple}. Multiplying the matrix by $\beta(y+d)$
preserves simplicity. The corresponding row evaluations are on
$X(y+d)$ and $f(y+d)X(y+d)$. For $|c|=1$ in the ordinary absolute
value the row is homogeneous and $f$ is constant by its difference
equation and density. In fact $f=\chi^{-1}$.

We need two separation facts for these simple spaces.
An isomorphism would give an invertible rational $U$ with
$(\sigma U)C'=CU$, where $C,C'$ are the two system matrices.
For the untwisted target at $d$ and any system at $d'$ with
$d-d'\notin\Q$, use the orbit $-d-1/p+\Z$.
The second matrix is locally invertible everywhere on that orbit
because all unshifted singularities are rational. The target is
locally invertible there except at its indicated point, where it
has an actual pole by Lemma~\ref{orbit}. Propagating invertibility
of $U$ from both tails gives invertibility at the two endpoints
of this bad step, a contradiction.

At equal shifts an isomorphism requires identical eigenvalue
multisets at infinity. To see this, diagonalize each constant
matrix there. At each order $y^{-n}$ a change $I+Ay^{-n}$
changes the off-block coefficients by a commutator with the constant
diagonal matrix, since $\sigma(y^{-n})=y^{-n}+O(y^{-n-1})$.
Divide by unequal eigenvalue differences to remove these blocks.
The infinite product converges formally in $y^{-1}$.
An intertwiner between blocks with distinct constant eigenvalues
has zero leading Laurent coefficient, hence vanishes. Invertibility
now gives equality including multiplicities.
The untwisted eigenvalues are $\rho_i^p/\rho_j$, of determinant
$c^{2(p-1)}$. Twisting changes the determinant to $c^{-2(p-1)}$.
Thus a twisted system can agree only if both absolute values of $c$
are one, already treated. Among the untwisted systems, three absolute determinant classes
contain more than one row. We compare the algebraic eigenvalues
in an embedding into $\mathbb C$. Let $R$ be the larger modulus
of the two roots of $x^2-ax+c$. Their product is $c$, so the
largest modulus of a transfer eigenvalue is $R^{p+1}/|c|$.
The complete list of coincidences is
\[
\begin{array}{c|c|c}
 |c|&\text{rows}& R\ \text{in the same order}\\ \hline
 1&\mathrm D,(\gamma)&(11+\sqrt{125})/2,\ (34+\sqrt{1152})/2\\
 27&\mathrm B,(\zeta),s_7&\sqrt{27},\ 9+6\sqrt3,\ 27\\
 64&(\alpha),s_{10}&16,\ 16 .
\end{array}
\]
In B the roots are conjugate nonreal numbers, hence have the
same modulus. The moduli distinguish the first two classes
internally. In the last class the two root pairs are $(16,4)$
and $(16,-4)$ respectively. For odd $p$ the four ratios
$\rho_i^p/\rho_j$ are all positive for $(\alpha)$, whereas
exactly two are negative for $s_{10}$. Thus the eigenvalue
multisets distinguish every pair of rows even in the last class.

Now $(p-1)D$ is a sum of $\xi^{-b}T_{12}(\xi y)$ over
$\xi\in\mu_{p-1}$ minus a polynomial of degree $<N$.
Apply $(\sigma-1)^N$ to kill that polynomial, including the case
$N=0$ by the identity. Equivalently one can kill the polynomial
before doing any grouping. The retained pair $1,-1$ before applying
this operator is
\[
 g(y)^{-1}Z_{12}(y)+(-1)^b h(y) f(y)Z_{21}(y)
\]
with $h$ nonzero rational: the reflection formula gives
$T_{12}(-y)=(J^{-1}T(y)J)_{12}/\det T(y)$, and
$T_{21}(y)=g(py)Z_{21}(y)$. This row has a nonzero component in
every untwisted candidate, also for $|c|=1$ since the coordinates
are distinct. The polynomial-killing operation cannot kill this
component. In a simple row space of dimension four a fixed nonzero
row would span an invariant line. Consequently $\sigma-1$ has
zero kernel there.

Eliminate the other pairs $\{\xi,-\xi\}$ in any fixed order, as in
\cite{VI}. At each stage the contribution of that pair for each
candidate is a finite sum of rows on $X(\pm\xi y+d)$.
Translation by $1/\xi$ advances those arguments by $1$ or $-1$.
All iterates belong formally to a finite direct sum over the current
shifts and candidates, using the rational system and its inverse.
Linear dependence provides one nonzero operator
$\sum_{k\in I}r_k(y)\tau_{k/\xi}$ killing this entire vector,
where $\tau_a$ means translation by $a$. Delete zero coefficients.
This calculation takes place with algebraic numbers. The same
operator is applied to the data and all remaining contributions.

In the ordered product of these operators there is a unique tuple
of indices whose sum of shifts $d_*$ is maximal for a suitable real
linear ordering modulo $\Q$. More precisely use a rational linear
functional to $\mathbb R$ on the span of $1/\xi\bmod\Q$, nonzero
on each of these finitely many nonzero vectors. Such a choice avoids
a finite union of hyperplanes. Maximize each summand separately.
All other tuples differ from $d_*$ by a nonrational shift. The
extreme coefficient is a product of nonzero translated rational
functions, hence nonzero. For the empty product take $d_*=0$.
The earlier integer shifts have already been absorbed by the
rational system in $(\sigma-1)^N$.

The surviving formal row lies in a finite direct sum of simple
spaces. For any candidate its untwisted component at $d_*$ is
nonzero and occurs with multiplicity one up to isomorphism, by
the separation facts. Its forward iterates span an invariant space
since translation is injective and dimensions are finite.
Project this space to the sum of all other components. If the
kernel were zero, a subspace of that other sum would surject onto
the distinguished simple space. This is impossible: filtering by
successive coordinate subspaces gives successive quotients zero
or isomorphic to one of the other simples. The first nonzero image
in the distinguished space would give an isomorphism. Hence the
kernel contains the entire distinguished summand by simplicity.
Solving for each of its four coordinate rows among forward iterates
and translating back by $-d_*$ proves the assertion.
This algorithm terminates when the rational rank stabilizes, since
a first dependent iterate makes the span stable. A wrong candidate
gives four zero functions and the true candidate an invertible
matrix. This proves Theorem~\ref{mainraw}.
\end{proof}

\begin{remark}[Finite input and losses]\label{loss}
The construction works over the number field of the rotation factors.
Clear all denominators after translation back and multiplication by
the balancing factors. Each recovered entry satisfies
\[
 L_0(y)T_{ij}(y)=\sum_d L_d(y)D(y+d),
\]
with integral polynomials after a common scaling and $L_0\ne0$.
For a wrong candidate the left side is zero. If $L_0=y^u(l+\cdots)$
with $v_p(l)=t$, recovering through degree $J$ to $h$ digits is
possible from precision $h+(J+1)t$ through degree $u+J$ on the
right. Indeed recursive division loses at most $t$ each time.
A tail bounded by that precision remains so after every integral
translation, by the binomial theorem. A uniform effective tail bound
can be taken from the worst of the finitely many bounds in \cite[Section~11]{I}.
For good pairs $v_p(p^m B_m)\ge m(p-2)/(p-1)$ by the factorization
below. The constant $T_{11}(0)=1$ detects the correct candidate.
This is a termination argument with computable losses. The elimination
can have very high cost. For a known row and an unrestricted entry use
\eqref{recoverraw} instead.
\end{remark}
\section{Logarithmic extraction and its inverse}\label{inverse}
The preceding step recovered the entries in the recurrence basis.
Directly reading their coefficients would bring us back to the
moment obstruction. Instead we separate the two directions of
the recurrence at infinity. Taking the logarithmic derivative
of a scalar factor turns its products into sums, and the leading
part of the resulting operator can be inverted without a loss of
precision. We specify the domain of that assertion below.

We use a specific input from \cite[Sections 2 and 4]{VI}.
We state its content since different normalizations give different
coefficients. Assume $p\nmid c\Delta$, let $\mathcal V$ be the integer
ring of the unramified splitting field of $X^2-aX+c$, and let
$\rho_i$ be its roots. Write $\rho_{i^*}=\varphi(\rho_i)$ for arithmetic
Frobenius and $\lambda_i=p^{-1}\log_p(\rho_i^p/\rho_{i^*})$.
Write $w=1/y$, $z=py$, and
$\mathcal W=\varprojlim_h(\mathcal V/p^h)((w))$.
The operator $\Theta=-w\,d/dw$ is well-defined levelwise.
A unit in this ring is inverted first over the residue field and
then by successive lifting.

\subsection{The frame input}
Use the step $K$ in the given basis.
\cite{VI} constructs $E(y)$ at infinity and $F(z)$ at zero, with
$E\in\GL_2(\mathcal V[[w]])$ and $F,F^{-1}$ Laurent series whose
degree $n$ coefficients have valuation at least $\max(0,-n)$.
In particular $F(py)$ is invertible in $\mathcal W$.
These frames can be made from the step without using any Taylor
coefficient of $T$. For specificity the construction diagonalizes the
ordered $p$-step product on the complement of the finite residue discs,
starting with its two simple spectral projectors modulo $p$ and lifting
off-diagonal terms by division by the eigenvalue differences. The
one-step multipliers in $K(y)E(y)=E(y+1)\diag(\mu_i(y))$ are then
normalized by moving their residual divisors to zero and telescoping
the shifted principal parts of their logarithms. We use exactly the
normalization of the scalar equation and separation of positive and
negative powers in that paper. Its output is
\[
 D_i(z)=1+\sum_{n\ge1}d_{i,n}(p/z)^n,\qquad
 d_{i,n}\in\mathcal V,\qquad d_{i,1}=-e/2 .
\]
In $S=F(py)^{-1}T(y)E(y)$ only entries $s_i=S_{i,i^*}$ survive.
They have the form
\begin{align}
 s_i&=\gamma_i\,s_i^-(w)\exp(\lambda_i z+P_i(z)),\label{fact}\\
 P_i(0)&=0,\qquad P_i(z+p)-P_i(z)=
                \sum_{k=1}^{p-1}\log D_i(z+k),\label{inc}\\
 \frac{s_i^-(w/(1+w))}{s_i^-(w)}
 &=\rho_{i^*}D_i(py)/\mu_{i^*}(y).\label{neg}
\end{align}
Here $\gamma_i$ is a unit, $s_i^-\in1+w\mathcal V[[w]]$,
$\exp P_i\in1+z\mathcal V[[z]]$ and $P_i'$ is bounded on the open
unit disc. These are imported results, including the construction
of the frames. Below the analytic inversion is proved for every
factorization with these properties, regardless of the matrix rank
or the origin of the equation. Fix one index and drop it in the proof.

\subsection{The averaging operator}
Let $B_\ell$ denote ordinary Bernoulli numbers in this section only,
$B_1=-1/2$. For $j\ge1$ define
\[
 b_j=p\lim_{a\to\infty}p^{-a}
       \sum_{\substack{0<x<p^a\\p\nmid x}} x^{-j}.
\]
\begin{lemma}\label{volk}
These limits exist, belong to $\Zp$ and satisfy
\[
 b_j=\sum_{k=1}^{p-1}\sum_{\ell\ge0}
  \binom{-j}{\ell}p^\ell B_\ell k^{-j-\ell}.
\]
The same limit for $(x+z)^{-j}$ on $|z|_p<1$ is obtained
by replacing $k$ by $k+z$.
\end{lemma}
\begin{proof}
Write $x=k+pu$ and expand in $pu/(k+z)$. Averages of
$u^\ell$ on $0\le u<p^a$ tend to $B_\ell$ by the power sum
formula. Uniformly in $a$ they have valuation at least
$-\lfloor\log_p(\ell+1)\rfloor$: expand in falling factorials
with integral Stirling coefficients and use
$p^{-a}\sum_{u<p^a}u^{\underline t}
=(p^a-1)^{\underline t}/(t+1)$.
This loss is dominated by $\ell$ in the binomial expansion.
All shifted unit denominators have norm one in the bounded series
norm. This proves both passage to the limit and integrality.
\end{proof}

\begin{theorem}[Isometric inversion on every tail]\label{inv}
Expand $\log D(z)=\sum_{n\ge1}c_nz^{-n}$ and put $a_r=c_{r+1}/p$.
For $m\ge2$ form the following quantity from the recovered matrix:
\[
 q_m=(-1)^{m-1}p^{-m}[y^m]\,(\Theta s)/s .
\]
For $m=1$ use the same expression minus $\lambda$.
Then
\begin{align}
 q_m&=\sum_{r\ge0}\binom{m+r-1}r a_r b_{m+r},\label{forw}\\
 b_m&=\sum_{r\ge0}\binom{m+r-1}r u_r q_{m+r},\qquad
 \sum_{r\ge0}u_r\frac{X^r}{r!}
       =\left(\sum_{r\ge0}a_r\frac{X^r}{r!}\right)^{-1}.
 \label{back}
\end{align}
With $s_p(r)$ the sum of base-$p$ digits, for $r>0$,
\[
 v_p(u_r)\ge r-\left\lfloor\frac{s_p(r)}{p-1}\right\rfloor
 \ge\left\lceil\frac{(p-2)r}{p-1}\right\rceil .
\]
For integral input $q$, the range
$0\le r\le \lfloor(h-1)(p-1)/(p-2)\rfloor$ suffices
modulo $p^h$. Within this range one may omit each term for which
the first bound is at least $h$. If $v_p(q_m)\ge -d$ uniformly
with $d\ge0$ integral, use $h+d$ in both truncation tests by
applying them to $p^d q$.
\end{theorem}
\begin{proof}
The logarithmic derivative of $s^-$ has strictly negative $y$-degrees.
Taking $\Theta$ in \eqref{fact} leaves $z(\lambda+P'(z))$ in positive
degrees. This proves $q_m=(-1)^{m-1}[z^{m-1}]P'$.
There is no need to take the logarithm of a general Laurent unit.

Let $\partial=d/dz$, $G(z)=\sum_{k=1}^{p-1}\log D(z+k)$.
The formal identity for the inverse of $(\exp X-1)/X$ gives
\[
 P'(z)=\frac1p\sum_{\ell\ge0}\frac{B_\ell p^\ell}{\ell!}
                  \partial^\ell G(z).
\]
Indeed $\|\partial\|\le1$ on bounded series, the Bernoulli bound in
Lemma~\ref{volk} and $v_p(\ell!)\le\ell/(p-1)$ give convergence,
and the inverse operator applied to $pP'$ gives
$P(z+p)-P(z)$ by Taylor expansion on each smaller disc of radius
greater than $|p|_p$. Also $v_p(c_n)\ge n-v_p(n)$ by taking
the logarithmic derivative of the integral series in $p/z$.
Thus we may substitute each $(k+z)^{-n}$ separately, since after
$\ell$ derivatives divided by $\ell!$ it contributes
$\binom{-n}{\ell}(k+z)^{-n-\ell}$. Both tails tend to zero in norm.
The coefficient of $z^{m-1}$ is therefore the coefficient in the
Volkenborn average of $\sum_n c_n(x+z)^{-n}$, with average
normalized by $p^{-a}$ at level $a$. Expanding in $z/x$ gives
\eqref{forw}, including its sign and the division by $p$.

We have $a_0=-e/2\in\mathcal V^\times$ and
$v_p(a_r)\ge r-v_p(r+1)$. The series with coefficients $a_r/r!$
has coefficient valuations at least
$r-v_p((r+1)!)\ge r-r/(p-1)$ by Legendre's formula.
Inverting the series preserves this linear bound by the recursive
product identity and the unit constant. Adding $v_p(r!)$ proves
the digit bound. The product formula
\[
 \binom{m+i-1}i\binom{m+i+j-1}j
 =\binom{m+i+j-1}{i+j}\binom{i+j}i
\]
proves that the operators compose by multiplication of exponential
generating functions. Rearrangement is legal by linear decay.
Both maps preserve the lattice of bounded sequences on indices
$m\ge M$ for any $M\ge1$, as well as all its scalar multiples.
They are mutual inverses, hence preserve the supremum norm.
This proves Theorem~\ref{maininv}.
\end{proof}

\paragraph{What precision is preserved?}
The isometry concerns the normalized sequences in \eqref{forw}.
To get $q_m$ modulo $p^h$ one needs the Laurent calculation modulo
$p^{h+m}$, including the inversion of $s$. In $\mathcal W$ every
level has a finite lower $w$-degree, so inversion at any specified
degree is a finite calculation. More explicitly a lift of the
inverse modulo $p$ is an ordinary Laurent series, and the error
belongs to $p\mathcal W$. Its geometric series truncates before
degree $h+m$ in the error. For a fixed product of finitely many
Laurent series bounded below at this level, the desired coefficient
uses only finitely many terms in each. High positive $y$-degrees
of $T$ disappear by restricted convergence. Thus this prescription
is finite and includes the price of changing scale.
For $D=(1+p/z)^{-e/2}$, a test kernel, the inverse generating
function equals $(-2/e)pX/(1-\exp(-pX))$. This follows by expanding
the logarithm and summing its exponential generating function.
In that test the coefficients are $(-2/e)p^r B_r(1)$.
The example does not identify the actual $D_i$ with that kernel.
\section{From untwisted averages to each Iwasawa series}\label{branch}
The recovered averages use only the units of $\Zp$. A Dirichlet
character of conductor prime to $p$ requires an additional choice
of residue classes. The conductor and the character are therefore
inputs to this step. Translating the summation variable separates
the classes, and the change of scale has to be carried into the
weight variable as well. This accounts for the conductor factor
in the interpolation formula.

Fix a primitive nontrivial Dirichlet character $\theta$ of conductor
$f>1$ prime to $p$, with values in a finite extension of $\Qp$.
Let $\omega=\omega_p$ be the Teichm\"uller character.
We use the Kubota--Leopoldt normalization \cite{KL}: for positive
$n\ge2$, writing $\xi$ for the primitive character inducing
$\vartheta\omega^{-n}$, one has
$L_p(1-n,\vartheta)=-(1-\xi(p)p^{n-1})B_{n,\xi}/n$.
Here $B_{n,\xi}=f_\xi^{n-1}\sum_a\xi(a)B_n(a/f_\xi)$ with conductor
$f_\xi$, and $B_n(X)$ are Bernoulli polynomials. This interpolation is
classical. See also the character transform of polygamma values in
Asakura--Hagihara \cite[Theorem 2.5]{AH}. We supply the change of
variables and endpoint terms for the present inverse.

\begin{theorem}[Conductor shift]\label{conduct}
For $1\le a<f$, $(a,f)=1$, put $u=a/f$ and choose $0\le s<p$
with $t=(u+s)/p\in\Zp$. For $j\ge1$ define
\begin{equation}\label{shiftformula}
 J_j(u)=\frac1p\sum_{\ell\ge0}\binom{-j}{\ell}(pt)^\ell b_{j+\ell}
                   +j\sum_{r=1}^s(pt-r)^{-j-1}.
\end{equation}
For $\theta(-1)=(-1)^j$ one has
\[
 \sum_a\theta(a)J_j(a/f)=j f^{j+1}L_p(j+1,\theta\omega^{-j}).
\]
The opposite parity gives zero. For even $j\ge2$ one also has
$b_j=pj L_p(j+1,\omega^{-j})$.
\end{theorem}
\begin{proof}
Use the average with denominator $q=p^h$ on $0\le x<q$,
omitting $x+u\notin\Zp^\times$. Replacing $x$ by $x-s$
moves the range to $[-s,q-s)$. The complete block $[0,q)$ with
offset $pt$ gives the series term by Lemma~\ref{volk}.
The extra endpoint pair for $1\le r\le s$ contributes
$((pt-r)^{-j}-(pt-r+q)^{-j})/q$, whose limit is the stated
positive correction. Thus \eqref{shiftformula} is the shifted average.

Replace $-j$ by the positive integers $n=(p-1)p^A-j$ as
$A\to\infty$. The complete-block expansion on each of the $p-1$
unit classes has binomial coefficients integral and the uniform
tail bound from Lemma~\ref{volk}; the factors of the form
$x_0^n$ for unit $x_0$ tend to $x_0^{-j}$. This justifies convergence
of averages, which would not follow from uniform convergence of
integrands alone. For $n$ the average including nonunits equals
$B_n(u)$ in the limit by summation of powers. Removing $x=s+pk$
subtracts $p^{n-1}B_n(t)$. The permutation $a\mapsto ft$ of
reduced residues satisfies $\theta(a)=\theta(p)\theta(ft)$.
The weighted average therefore equals
$f^{1-n}(1-\theta(p)p^{n-1})B_{n,\theta}$.
In the compatible parity this equals
$-nf^{1-n}L_p(1-n,\theta\omega^{-j})$. Pass to the limit.
The other parity gives zero by reflection of Bernoulli polynomials.
For $u=0$ the same calculation with the ordinary Bernoulli numbers
proves the untwisted assertion. No pole is approached at $j+1>1$.
\end{proof}

\begin{corollary}[All branches and finite precision]\label{jet}
For any fixed $b$ compatible with $\theta(-1)=(-1)^{1-b}$,
the values in Theorem~\ref{conduct} with $j+1=b+(p-1)i$ and
$i$ in any final segment determine the full integral Iwasawa series
in the coordinate $X=(1+p)^{-i}-1$, with the normalization
\[
 \mathcal L_b((1+p)^{-i}-1)
       =L_p(b+(p-1)i,\theta\omega^{1-b}).
\]
In particular for the triangular row write $\psi$ for the nontrivial
character of conductor three, $\chi=\psi(p)$ and $\delta_p=B_4$
in the raw notation of the introduction. For $f=3$, $\theta=\psi$,
$j=3$, the quartic value satisfies
\[
 \delta_p=\frac{\chi}{18}\big(J_3(1/3)-J_3(2/3)\big).
\]
\end{corollary}
\begin{proof}
We recall the integral construction of \cite{II,IV}
\cite[\S14]{II}\cite[\S5]{IV}. At $q=p^h$ set
\[
 I_h(g)=\theta(p)^h\sum_a\theta(a)\left(
 \sum_{1\le x<aq/f}^{*}g(x)-\frac af\sum_{1\le x<q}^{*}g(x)\right),
\]
where stars omit multiples of $p$. For functions at level $q$,
write $pa=fc+a'$. The $c$ new complete blocks cancel the matching
part of the subtraction, and $\theta(a')=\theta(p)\theta(a)$.
This proves compatibility. The norm bound one extends the limit
$I$ to all continuous functions by uniform approximation.
For $n\ge2$ with $(-1)^n=\theta(-1)$ the power sum for $x^{n-1}$
up to $aq/f$ has endpoint $1+aq/f-r_a/f$ with $r_a\equiv aq\bmod f$
in $[1,f-1]$. Summing Bernoulli polynomials divided by $n$ cancels
the initial constant, the complete block tends to zero, and
$\theta(p)^h\theta(a)=\theta(r_a)$. Reflection and removal of
multiples of $p$ give
$I(x^{n-1})=\theta(-1)f^{1-n}(1-\theta(p)p^{n-1})B_{n,\theta}/n$.
Taking $n=1-k+(p-1)p^A$ yields
$I(x^{-k})=(-f)^k L_p(k,\theta\omega^{1-k})$.
Consequently the integral series is
\[
 \mathcal L_b(X)=(-f)^{-b}
  I\left(x^{-b}(1+X)^{\log_p((fx)^{p-1})/\log_p(1+p)}\right).
\]
The exponent belongs to $\Zp$, so integrating its binomial
coefficients gives integral coefficients. To check the conductor
factor, set $X=(1+p)^{-i}-1$ and $k=b+(p-1)i$.
The multiplier becomes $(fx)^{-(p-1)i}$, giving
$(-f)^{-k}I(x^{-k})$ as required. In particular the conductor
multiplies the integration variable. Using $x/f$ in the
exponent would introduce the factor $f^{2(k-b)}$ in the
interpolated values. Finite-order twists are obtained by
substituting a $p$-power root of unity times $1+X$ for $1+X$,
with the character on $fx$ specified by the displayed exponent.

For a jet modulo $(p^h,X^r)$ choose $n=h+r-1$ consecutive
admissible indices, with $j\ge2$. Let $x_i=(1+p)^{-i}-1$.
The interpolation polynomial at the $n$ nodes has the required
jet. Indeed reducing $X^k$, $k\ge n$, modulo $\prod_i(X-x_i)$
gives coefficient of degree $t<n$ divisible by $p^{k-t}$:
this holds for $k=n$ by elementary symmetric functions, and
multiplication by $X$ followed by reduction proves induction.
The series of remainders therefore converges. The denominators
in Lagrange interpolation have valuation at most
$D=n-1+v_p((n-1)!)$ since $v_p(x_i-x_{i'})=1+v_p(i-i')$
by the binomial theorem. Values to $h+D$ digits suffice.
For each such value use $H=h+D+1+v_p(j)$ digits of $b$
and $0\le\ell<H$ in \eqref{shiftformula}. The factor $1/p$
and division by $j$ account for the two losses. Apply
\eqref{back} at precision $H$ for every required index.
Increasing $h,r$ proves uniqueness and recovery. Finally
$3\cdot3^4=243$ and $(27\chi/2)/243=\chi/18$ by the quartic
comparison of \cite{II}, Theorem 13.2. This proves
Theorem~\ref{mainbranches} for good pairs.
\end{proof}

\paragraph{The three coalescences.}
In these cases there is a second, less intrinsic route from the
recovered matrix. Undo $G$ and solve the polynomial intertwining
equation of \cite{V}, Sections 2--5. More explicitly, if
$\sigma Z\,U=VZ$ and $U_{22}=0$, subtract $U_{21}(L,P)$ from
$(U,V)$. The remainder on the right has every column proportional
to $(\sigma Z)e_1$. That direction cannot be rational by
Lemma~\ref{simple}: a rational direction gives a nontrivial rational
relation on entries, while the row-evaluation kernel is invariant
and the evaluation nonzero. Hence the remainder is zero.
The least common denominator of $P$ is $\prod_{r=1}^p(py+r)^e$:
at each $-r/p$ the unique pole factor has nonzero leading rank-one
part, all earlier factors are invertible, the next factor if present
maps $e_1$ to a nonzero vector, and later ones are invertible.
Thus the normalized minimal $U_{21}$ is
$(1+y)^e\prod_{k=1}^{p-1}(1+py/k)^e$.
Taking the root with constant one after removal of $(1+y)^e$
gives $D_0(y)=\prod_{k=1}^{p-1}(1+py/k)$.
Let $g(0)=0$ and $g(y+1)-g(y)=\log D_0(y)$.
The restricted solution is obtained by expanding the logarithm
and summing powers: term $i$ has valuation at least
$i-v_p(i)-\lfloor\log_p(i+1)\rfloor$ by falling factorials.
For a positive integer $l$ the identity
\[
 g(y+l)-g(y)-g(l)=\sum_{1\le x<pl}^{*}\log(1+py/x)
\]
follows by iteration. Taking coefficient $y^j$, dividing by $l$,
and letting $l=p^a\to0$ gives
$b_j=(-1)^{j-1}j(j+1)p^{-j}[y^{j+1}]g$.
Thus the same conductor shift applies, without assuming a
splitting of the coalescing lines. This route uses the universal
denominator and makes no assertion about a quartic constant
for the exceptional rows. Together with the preceding character
calculation it completes Theorem~\ref{mainbranches} for the
coalescing pairs as well.

\paragraph{An endpoint check.}
The conductor-three differences in \eqref{shiftformula} at $j=3$
for $p=5,7,11$ are respectively $10562,11741,45396$ modulo
$p^6$. Multiplying by $\chi/18$ gives $11566,85621,1769039$.
At $p=5$ the first residue is a unit. The endpoint term in
\eqref{shiftformula} cannot be dropped even at low precision.
\section{All orders of the raw matrix}\label{periods}
The preceding inverse has a forward companion. This gives a
convergent period formula and specifies exactly what remains
outside its depth-one factors.

\begin{theorem}[Reassembly with no unknown scalar normalizations]\label{assembly}
For each good pair form the data of Section~\ref{inverse}.
Use \eqref{forw} also at $m=1$ and define
\[
 t_{i,m}=\lambda_i\mathbf1_{m=1}+(-1)^{m-1}q_{i,m},\quad
 H_{i,0}=1,\qquad
 H_{i,k}=\frac1k\sum_{m=1}^k t_{i,m}H_{i,k-m}.
\]
Let $N_i(z)=F_i(z)s_i^-(p/z)e_{i^*}^\tr E(z/p)^{-1}$, where
$F_i$ is a column. Put
\[
 C_{i,n}=\sum_{k\ge0}H_{i,k}[z^{n-k}]N_i(z).
\]
Then there are unique scalars $\gamma_i$ solving
$\sum_i\gamma_i C_{i,0}=T(0)$. A unit minor of size two suffices.
For every $n\ge0$ one has
\[
 [z^n]T(z/p)=\sum_i\gamma_i C_{i,n}.
\]
For precision $p^h$ one may omit every $k>(h+n)(p-1)/(p-2)$.
\end{theorem}
\begin{proof}
The logarithmic derivative in \eqref{fact} gives the displayed
recursion by multiplying back by $\exp(\lambda_i z+P_i(z))$.
This exponential is the product of $\exp(\lambda_i z)$ and an
integral series. Hence $v_p(H_{i,k})\ge-v_p(k!)$.
The negative factor in \eqref{neg} is also computable. If two
approximations to $s_i^-$ first differ in degree $r>0$ by $u w^r$,
the corresponding ratios first differ by $-ruw^{r+1}$ since
$(w/(1+w))^r-w^r=-rw^{r+1}+O(w^{r+2})$.
Thus solve successively, allowing $v_p(r)$ digits for the division
at step $r$. Existence and integrality use the frame input.

The term of index $k$ costs at least
$\max(0,k-n)-v_p(k!)$, proving the cutoff and absolute convergence
in the non-Archimedean norm. Substitution in \eqref{fact} now gives
the identity with the original scalars. At $n=0$ all $k>0$ vanish
modulo $p$. Every negative Laurent degree in the product for $N_i$
also vanishes modulo $p$. Its degree zero therefore reduces to
$\bar F_{i,0}e_{i^*}^\tr\bar E(\infty)^{-1}$. Here $\bar F_{i,0}$
is column $i$ of an invertible matrix because reduction of the
Laurent ring sends negative degrees to zero and respects products.
These two matrices are linearly independent over the residue field
by multiplying by $\bar E(\infty)$ on the right. A unit minor
exists and determines both scalars. For numerical use the cutoff
controls the discarded terms only. In the retained recursion up to
$K$, input precision $h+2v_p(K!)$ for $t_{i,m}$ and $N_i$ suffices:
induction using integral $t_{i,m}$ gives loss at most $v_p(k!)$
through step $k$, since a perturbation in $t$ multiplies an entry
of valuation at least $-v_p((k-m)!)$. To make the error in the
normalizing scalars explicit, use the same cutoff
$K=\lfloor(h+n)(p-1)/(p-2)\rfloor$ also at degree zero.
For $k>K$ the omitted terms there cost at least
$k-v_p(k!)>h+n$. Each retained term is known to
$h+v_p(K!)$ digits. Put $d=\min(n,v_p(K!))$. The unit minor
therefore gives both scalars to $h+d$ digits. For $k\le K$ each
term of $C_{i,n}$ has valuation at least $-v_p(K!)$ and also at
least $-n/(p-1)$ by the convolution bound. The remaining terms
have valuation at least $h$. Thus $v_p(C_{i,n})\ge-d$ and
multiplication by the recovered scalars still gives $h$ digits.
This proves Theorem~\ref{mainperiod}.
\end{proof}

\paragraph{A direct triangular formula past the factorial boundary.}
The projection of \cite[Section~2]{II}, gives an alternative that
does not require the eigenframe. In its notation let $S_d$ be the
degree $d$ digit multiplier in $y$, $E_\pm$ its two critical
functionals with variable $\tau=1/y$, and let $U$ have rows
$(1,E_\pm((1-4u-2\tau u^2)/3))$. This $U$ has integral inverse,
as its constant slopes are $1/(9\pm6\sqrt3)$ with unit difference.
Set $V_d=U^{-1}(E_+(S_d),E_-(S_d))^\tr$.
Then, for $R_n=(A_n,B_n)$,
\[
 R_n^\tr=p^{-n}\sum_{d\ge n}[\tau^{d-n}]V_d,\qquad
 v_p\left(p^{-n}[\tau^{d-n}]V_d\right)\ge d-v_p(d!)-n.
\]
Indeed the two identities on the common annulus in that paper
give $\sum y^d V_d(1/y)$, and its degree $n$ selects precisely
the displayed coefficient. The bound follows from integral
projection and the factorial estimate. For $n=p-1$ modulo $p$
there are exactly two potentially contributing indices $p-1,p$:
$d-v_p(d!)\ge p$ for $d\ge p+1$ by
$v_p(d!)\le(d-1)/(p-1)$ and rounding up. In particular
\[
 R_{p-1}^\tr\equiv p^{1-p}
      \big(V_{p-1}(0)+[\tau]V_p\big)\pmod p .
\]
This specifies the missing correction without extrapolating the
pure-weight finite-word formula. At every $n$ the same cutoff as
in Theorem~\ref{assembly} works for absolute precision. These
expressions retain arithmetic frame factors or local projections.
They do not imply finite depth-one identities for individual raw
coefficients.

\section{What the integral replacements encode}\label{ghost}
We make a precise comparison at the level of scalar factors.
For the triangular row put $s^2=3$, label $\rho_\pm=9\pm6s$,
and write $\lambda_0=(\lambda_++\lambda_-)/2$.
From \cite[Section~8]{VI}, take its odd integral measure $\nu$ with
$M_n=\int x^{-n}\,d\nu(x)$ equal to
$L_p(n,\chi_{12}\omega^{1-n})$ for odd $n$ and zero for even $n$.
In particular $s M_1=(\lambda_+-\lambda_-)/2$.
For a series $H$ with constant one call $[z^n]zH'/H$ its $n$th
logarithmic coefficient.

Here conjugation denotes the involution $s\mapsto-s$ of the
quadratic algebra $\Qp[s]/(s^2-3)$. At a split prime it exchanges
the two evaluations in $\Qp$, and integrality is componentwise.

\begin{proposition}[A compatible replacement and an obstruction]\label{replace}
The normalized difference of the logarithmic coefficients of the
two Artin--Hasse factors cannot equal the inverse moments in all
odd degrees. There are integral conjugate replacements $H_\pm$
agreeing with $\exp(\lambda_\pm z)$ modulo $z^p$ which recover
all the moments after explicit rescaling and continuation.
\end{proposition}
\begin{proof}
For $E_p(\lambda z)=\exp(\sum_{r\ge0}(\lambda z)^{p^r}/p^r)$
the logarithmic coefficients vanish away from $p$-powers.
Along $n=1+(p-1)p^r$ with $r\ge1$ they vanish, while
$M_n\to M_1\ne0$. Indeed by \cite{VI}
$s M_1=(1-\chi_{12}(p)/p)\log_p(2+s)$ and the algebraic unit
$2+s$ is not a root of unity, as is seen at the real embedding.
The logarithm is injective on principal units, by its inverse
exponential, and a suitable power is a principal unit.
This disproves the claimed identification even on the first class.

For each representative $1\le b\le p-1$, project the pushforward
of $\nu$ by $x\mapsto1/x$ to moments of degree $b\bmod(p-1)$.
Explicitly average its pushforwards by multiplication by
$\xi\in\mu_{p-1}$ with weights $\xi^{-b}/(p-1)$, calling the result
$\nu_b$. Orthogonality verifies the claim. Put $u=1+p$ and
\[
 \mu=\nu_1+\sum_{b=2}^{p-1}
       \big(u^{-b}[u]_*\nu_b-\nu_b\big),\qquad
 H_\pm(z)=E_p(\lambda_0 z)
   \exp\left(\int-\log(1\mp s z x)\,d\mu(x)\right).
\]
Here $[u]_*$ denotes pushforward by multiplication by $u$.
Integrality of the second factor follows by approximating its
integral by finite sums on residue classes. Exponentiating gives
products of $(1\mp szx)^{-a}$ with $a\in\Zp$, whose binomial
coefficients are integral. Convergence in each fixed degree
passes through exponentiation because that degree is a polynomial
in finitely many inputs over the fraction field. Artin--Hasse
integrality follows from its product over $p\nmid m$ of
$(1-z^m)^{-\mu_{\rm Mob}(m)/m}$, proved by taking logarithms
and using the divisor sum of the M\"obius function.
The first logarithmic coefficients are $\lambda_\pm$ and those
of degrees $2,\ldots,p-1$ vanish. The recursion in
Theorem~\ref{assembly} gives the asserted jets.

At odd $n$ the difference of logarithmic coefficients divided
by $2s^n$ is $M_n$ on class one and $(u^{n-b}-1)M_n$ on the
other classes. Divide when $n>b$, allowing the loss
$1+v_p(n-b)$. Recover $n=b$ by continuity along $b+(p-1)p^r$.
Conjugation exchanges the two prescriptions. These are new
chosen factors. To insert them in the matrix use the nonnegative
part of $\sum_i H_i\gamma_i N_i$ and replace its first $p$
coefficients by the original ones. Negative Laurent tails converge
by the same estimates as in Theorem~\ref{assembly}, which also
give integrality in degrees $n<p$ since $k-v_p(k!)\ge p-1$
for $k\ge p$. The corrected matrix has invertible constant term.
The moment assertion concerns the factors before this projection.
It asserts neither a new unmodified shift identity nor uniqueness
of the chosen integral replacement.
\end{proof}
\section{A rational source for two weight families in the triangular row}
\label{fifth:sec}

The inhomogeneous column of the recurrence yields two measures after
a change of variables. The comparison with the first two nonconstant
transfer coefficients uses the period evaluations of \cite{II}.
We distinguish this comparison from the assertion still needed at
weight five.

\subsection{The inhomogeneous hypergeometric equation}
Write $\theta_z=z\,d/dz$ and put
\[
 Q(t)=(2t+1)(9t(t+1)+3),\qquad
 \mathcal L=\theta_z^3-zQ(\theta_z)-27z^2(\theta_z+1)^3.
\]
For a pair $(u_0,u_1)$ define a sequence by
\[
 (n+1)^3u_{n+1}=Q(n)u_n+27n^3u_{n-1}\qquad(n\ge1).
\]
Write $a_n,b_n$ for the sequences with pairs $(1,3),(0,27)$.
For $f(z)=\sum u_nz^n$, coefficient comparison gives
$\mathcal Lf=(u_1-3u_0)z$. We work over $\mathbb Q$ and put
\[
 P=1-6z-27z^2,\qquad J=1+27z^2,\qquad x=z/P,\qquad
 C_m=3^m\binom{2m}{m}.
\]
The inverse $z=z(x)$ is the unique formal series with initial term $x$.
Half powers of series with constant term one have constant term one.
Write $\theta=x\,d/dx$. For $Y=\sum y_m x^m$ put
\[
 \mathcal B Y=P^{-1/2}\sum_{m\ge0} C_m y_m (z/P)^m,\qquad
 \mathcal G=\theta^2-x^3(\theta+1)(\theta+2).
\]
The triangular map $\mathcal B$ has nonzero diagonal entries and is
invertible over $\mathbb Q$. Write $\psi(m)=0,1,-1$ according as
$m$ is $0,1,2$ modulo three.

\begin{theorem}[Transformation of both columns]\label{fifth:pull}
Writing $f=\mathcal B Y$ gives
\begin{align}
 \mathcal L\mathcal B Y&=J\mathcal B(\theta\mathcal G Y),
 \label{fifth:operator}\\
 \theta\mathcal G Y&=\frac{u_1-3u_0}{6}\frac{x}{1+x+x^2},
 \qquad y_0=u_0. \label{fifth:forcing}
\end{align}
The first column has $y_{3j}=(3j)!/(27^j(j!)^3)$ with other residue
classes zero. Its generating function is
\begin{equation}\label{fifth:hyp}
 \sum_{n\ge0}a_nz^n=P^{-1/2}
 \sum_{j\ge0}\frac{(6j)!}{(3j)!(j!)^3}\left(\frac zP\right)^{3j}.
\end{equation}
For the second column $y_0=0$ and
\[
 y_m=\frac92\sum_{\substack{1\le d\le m\\ d\equiv m\bmod 3}}
  \frac{\psi(d)}{d^3}
  \prod_{\substack{d<j\le m\\j\equiv m\bmod3}}
       \frac{(j-1)(j-2)}{j^2}\qquad(m\ge1).
\]
\end{theorem}
\begin{proof}
On $P^{-1/2}x^t$ the first logarithmic derivative has multiplier
$V=(t+1/2)J/P-1/2$, since $\theta_z P=P-J$. The next two multipliers
are $V^2+\theta_z V$ and $V^3+3V\theta_zV+\theta_z^2V$.
Put $D=1-18z-27z^2$. Dividing the result of applying $\mathcal L$
by the monomial gives
\begin{align*}
 &D(V^3+3V\theta_z V+\theta_z^2 V)
 -(27z+81z^2)(V^2+\theta_z V)\\
 &\hspace{14mm}-(15z+81z^2)V-3z-27z^2\\
 &=J\left(t^3-1728x^3(t+1/2)(t+3/2)(t+5/2)\right).
\end{align*}
For a polynomial check put $R=J/P$, $s=t+1/2$.
The coefficients in descending powers of $s$ on the left are
\[
 \begin{aligned}
 &DR^3=J(1-1728x^3),\\
 &3DR\theta_zR-(3D/2+27z+81z^2)R^2
   =-J(3/2+5184x^3),\\
 &D\theta_z^2R-(3D/2+27z+81z^2)\theta_z R
       +(3D/4+12z)R=J(3/4-3456x^3),\\
 &-D/8-(27z+81z^2)/4+(15z+81z^2)/2-3z-27z^2=-J/8 .
 \end{aligned}
\]
Here one substitutes $P^3-1728z^3=DJ^2$,
$\theta_z R=(6z+108z^2-162z^3)/P^2$ and differentiates that quotient.
Finally $C_{t+1}/C_t=12(t+1/2)/(t+1)$ for $t\ge0$. Three applications
turn the second term of the multiplier, after multiplication by $C_t$,
into $-C_{t+3}(t+1)(t+2)(t+3)x^3$. This proves
\eqref{fifth:operator}, including the order of the operators.

To transform the source $z$, extract the coefficient of $x^m$ in
$z\sqrt P/J$. The identity $dx/x=(J/P)\,dz/z$ gives
\[
 [x^m]\frac{z\sqrt P}{J}=[z^{m-1}]P^{m-1/2}.
\]
Indeed substitution in the formal residue preserves the residue since
$x^{j-1}dx$ is exact for $j\ne0$ and $dx/x$ has residue one.
For $m\ge1$, use $(b)_j=b(b+1)\cdots(b+j-1)$ with $(b)_0=1$ to obtain
\[
 [z^{m-1}]P^{m-1/2}
 =(3/2)_{m-1}
 \sum_{k=0}^{\lfloor(m-1)/2\rfloor}
 \frac{(-6)^{m-1-2k}(-108)^k}{(m-1-2k)!(2k+1)!}.
\]
In the binomial expansion the falling factorial of length $m-1-k$
is $(3/2)_{m-1}/(3/2)_k$ and $k!(3/2)_k=(2k+1)!/4^k$.
With $\lambda^2=-108$ the sum equals
\[
 \frac{(-6+\lambda)^m-(-6-\lambda)^m}{2\lambda\,m!}
 =\frac{12^m}{12m!}\psi(m).
\]
The numbers $(-6\pm\lambda)/12$ are the two primitive cube roots of
unity and their difference is $\lambda/6$. Since
$(3/2)_{m-1}=2(1/2)_m$ the desired coefficient is $C_m\psi(m)/6$.
The constant coefficient vanishes. Dividing by $C_m$ and using
$\sum_{m\ge1}\psi(m)x^m=x/(1+x+x^2)$ proves \eqref{fifth:forcing}.

Comparing coefficients now gives, with negative subscripts set to zero,
\[
 y_m=\frac{(m-1)(m-2)}{m^2}y_{m-3}
       +\frac{u_1-3u_0}{6m^3}\psi(m)\quad(m\ge1).
\]
Iteration proves the two column formulas. Multiplication by
$C_{3j}$ gives \eqref{fifth:hyp}. In $v=x^3$ the first
$Y$ is the Gauss series ${}_2F_1(1/3,2/3;1;v)$, as
verified by the ratios of consecutive coefficients.
\end{proof}

\subsection{Two bounded measures from the second source}
Fix $p\ge5$ and put $\chi=\psi(p)$. Let $H(U)=9U/(2(1+U+U^2))$
be the second source in \eqref{fifth:forcing}. For a bounded
$\mathbb Z_p$-valued measure $\mu$ on $\mathbb Z_p$ write
$\mathcal A_\mu(U)=\int U^a\,d\mu(a)$ at $U=1+T$, so that the
coefficient of $T^j$ is the integral of $\binom aj$.
For the Kubota--Leopoldt values use the convention of \cite{II},
with $\omega_p$ the Teichm\"uller character. Explicitly, if the
primitive character inducing $\vartheta\omega_p^{-n}$ is $\xi$,
\[
 L_p(1-n,\vartheta)=-(1-\xi(p)p^{n-1})B_{n,\xi}/n
 \quad(n\ge2).
\]
For primitive conductor $f$ the generalized Bernoulli numbers are defined by
\[
 \sum_{j\ge0} B_{j,\xi}w^j/j!
 =\sum_{a=1}^{f}\xi(a)w e^{aw}/(e^{fw}-1).
\]
Only positive even indices are needed for the trivial
character. We use interpolation and continuity away from the
possible pole at one.

\begin{theorem}[Moments of the two source measures]\label{fifth:mom}
There are bounded integral measures $\mu_+,\mu_-$ with transforms
\[
 \mathcal A_+(U)=H(U)/3,\qquad
 \mathcal A_-(U)=-\frac{2+U}{9U}H(U).
\]
For $k\ge2$ use $\mu_+$ when $k$ is even and $\mu_-$ when $k$ is odd,
and denote the resulting unit integral of $a^{-k}$ by $M_k$.
Then
\begin{align}
 M_k&=
 \begin{cases}
 \dfrac32 L_p(k,\psi\omega_p^{1-k}) & k\ \text{even},\\[2mm]
 \dfrac{1-3^{1-k}}2 L_p(k,\omega_p^{1-k}) & k\ \text{odd}.
 \end{cases} \label{fifth:M}\\
 M_k&\equiv
 \chi^{hk}\sum_{\substack{1\le a<p^h\\p\nmid a}}\psi(a)a^{-k}
 \pmod{p^h}\qquad (h\ge1).
 \label{fifth:one}
\end{align}
In particular the finite accuracy in \eqref{fifth:one} does not
deteriorate at weights divisible by $p-1$ or at $p=5$.
\end{theorem}
\begin{proof}
Put $q=p^h$. On the residue class represented by $0\le a<q$ set
\[
 \mu_+(a+q\mathbb Z_p)=\frac{\psi(a)+\psi(q-a)}2,\qquad
 \mu_-(a+q\mathbb Z_p)=\chi^h\frac{\psi(a)-\psi(q-a)}2 .
\]
These assignments include $h=0$ and are integral. In summing over
$a+jq$, $0\le j<p$, complete triples of character values add to zero.
If $p\equiv1\bmod3$, the remaining character sum is $\psi(a)$.
If $p\equiv2\bmod3$ it is $\psi(a)+\psi(a+q)=\psi(q-a)$.
Replacing $j$ by $p-1-j$ gives the reflected assertion for the other
summand. Thus in the second case the two summands are interchanged,
and the sign of their difference is absorbed by the factor $\chi^h$.
This proves compatibility. Finite additivity on compact open sets
and the uniform bound give integrals of continuous functions by uniform
approximation by locally constant functions. For units the power
$a^{-k}$ depends only on $a\bmod q$ to precision $q$. Replacing
$a$ by $q-a$ in the reflected term introduces the factor $(-1)^k$
to this precision, proving \eqref{fifth:one}.

To find the transforms take the cofinal subsequence of even $h$,
so $q\equiv1\bmod3$. Then
\[
 S_q(U)=\sum_{a=0}^{q-1}\psi(a)U^a
    =(U-U^2)\frac{1-U^{q-1}}{1-U^3}
    \longrightarrow\frac{U-1}{1+U+U^2}.
\]
The limit is coefficientwise in $\mathbb Q_p[[T]]$ since
$\binom{q-1}{j}\to\binom{-1}{j}$ for each $j$, and the factor $1-U$
cancels before taking the limit. The reflected polynomial equals
$1+U^q S_q(U^{-1})$, with limit $(1+2U)/(1+U+U^2)$.
Half the sum and half the difference give the asserted transforms.

On multiplying a residue class by $p$, the masses acquire the factors
$\chi$ and $1$, respectively. Hence for $r\ge1$ the unit moments of
$a^r$ multiply the full moments by $1-\chi p^r$ and $1-p^r$.
The full moments follow by setting $U=e^w$. Indeed
\[
 \mathcal A_+(U)=\frac32\frac{U-U^2}{1-U^3},\qquad
 \mathcal A_-(U)=\frac1{2(1-U)}-\frac3{2(1-U^3)}.
\]
Consequently for $r\ge1$ one obtains
\[
 \begin{aligned}
 r![w^r]\mathcal A_+(e^w)&=-3B_{r+1,\psi}/(2(r+1)),\\
 r![w^r]\mathcal A_-(e^w)&=(3^{r+1}-1)B_{r+1}/(2(r+1))
 \qquad(r\text{ odd}).
 \end{aligned}
\]
In the latter identity the two simple poles cancel.

Take $r=(p-1)p^j-k>0$ and let $j$ tend to infinity. The functions
$a^r$ converge uniformly to $a^{-k}$ on the units by
$a^{p-1}\in1+p\mathbb Z_p$. With $n=r+1$, the twist
$\omega_p^{1-k-n}$ is trivial and the primitive characters in the
two cases are $\psi$ and the trivial character. Applying interpolation
to the unit moments and then continuity at $k$ proves \eqref{fifth:M}.
A trivial branch at $k>1$ causes no singularity.
\end{proof}

\subsection{The exact comparison and its remaining defect}
Let $T$ be the transfer of \cite{II}, Theorem 2.1, and write
\[
 e_1^{\mathsf t}T(z/p)=(1+c_3z^3+\alpha z^5,\,
             \delta_p z^4+\beta z^5)+O(z^6).
\]
The cubic period is denoted by $c_3$ to distinguish it from the sequence term $a_p$. Define
\[
 \mathfrak l_{p,k}=\lim_{h\to\infty}
 \frac{1}{(k-1)p^h}\sum_{\substack{1\le a<p^h\\p\nmid a}}a^{1-k}
 \quad(k=3,5).
\]
\begin{corollary}[Common source through weight four]\label{fifth:comp}
With the preceding measures and every $p\ge5$ one has
\[
 c_3=-3M_3,\qquad \delta_p=9\chi M_4,\qquad
 20\alpha+9M_5=\frac{20}{9}(9\alpha+2\mathfrak l_{p,5}).
\]
The last left side belongs to $p\mathbb Z_p$. Its vanishing is
equivalent to the proposed characteristic-zero quintic identity.
\end{corollary}
\begin{proof}
For clarity, $\mathfrak l_{p,k}=L_p(k,\omega_p^{1-k})$.
To verify this, take even $r=(p-1)p^j+1-k\ge2$ and $q=p^h$.
By the power sum formula, the average over units of $a^r$ with
denominator $q$ is
\[
 (1-p^{r-1})B_r+
 \sum_{d=1}^r\binom rd\frac{B_{r-d}}{d+1}
               q^d(1-p^{r-1-d}).
\]
The error has valuation at least $h-2$ uniformly in $r$.
Indeed $v_p(B_m)\ge-1$ follows inductively by applying the ordinary
power sum formula at $p$ and dividing by $p$. The leading term is
$B_m$, the remaining factors $p^d/(d+1)$ have valuation at least
one, and the average has valuation at least $-1$. The extra factor
$1-p^{r-1-d}$ loses at most one digit. For fixed $h$, let $j$ tend to
infinity. The leading term is
$-rL_p(1-r,\omega_p^{1-k})$ by interpolation, and the finite powers
converge to $a^{1-k}$. Letting $h$ tend to infinity gives the claim.
Now \cite{II} gives $c_3=-4\mathfrak l_{p,3}/3$ and
$\delta_p=(27\chi/2)L_p(4,\psi\omega_p^{-3})$.
Equation \eqref{fifth:M} yields the first two assertions and
$M_5=40\mathfrak l_{p,5}/81$. The residue theorem of \cite{II} gives
$9\alpha+2\mathfrak l_{p,5}\equiv0\bmod p$ for $p\ge7$, and at five
it gives the same congruence after multiplication by five.
The prefactor $20/9$ absorbs that factor.
\end{proof}

Here is a finite criterion involving only the two transformed sources
and character sums. Write $c=-27$ and let $V_n$ be the row
\[
 \frac{n^3}{c^n}
 \left(a_{pn} b_{n-1}-\chi p^3 b_{pn}a_{n-1},\
       \chi p^3 b_{pn}a_n-a_{pn}b_n\right).
\]
Use the sequences in Theorem~\ref{fifth:pull}, with $a_p$ in this row
always a sequence term. For $d\ge5$ let $P_d(y)$ be the row polynomial
of degree at most $d$ interpolating $V_n$ at $1,\ldots,d+1$.
By the two-column reconstruction of \cite[Section~10]{II},
$V_n=e_1^{\mathsf t}T(n)$. Indeed the determinant of the matrix
with columns $(a_n,a_{n-1})^{\mathsf t},(b_n,b_{n-1})^{\mathsf t}$
is $c^n/n^3$, starting at $-27$ and multiplied by $c n^3/(n+1)^3$
at each step. In the iterated transfer identity the cubic coefficient
of the second initial column scales by $\chi p^3$ since $T_{12}$
vanishes through degree three, giving the displayed inverse row.

For $h\ge1$ take $d=\lceil4(h+5)/3\rceil$. Then
\[
 (\alpha,\beta)\equiv p^{-5}[y^5]P_d(y)\pmod {p^h},
\]
since the coefficient of $y^j$ in the unscaled transfer has valuation
at least $3j/4$ by \cite{II}, Theorem 2.1, and interpolation of a
monomial is its integral remainder modulo $\prod_{n=1}^{d+1}(y-n)$.
Consequently the proposed equality at weight five is equivalent to
the following divisibility for every $h\ge1$, with this choice of $d$,
\[
 20p^{-5}[y^5](P_d)_1+
 9\chi^h\sum_{\substack{1\le a<p^h\\p\nmid a}}\psi(a)a^{-5}
 \in p^h\mathbb Z_p.
\]
The formula tests a specific defect by the source of the second
column. The hypergeometric pullback alone does not show its vanishing.
In particular a change of the independent variable does not commute
with extraction of coefficients at multiples of $p$.
\section{The three coalescences and their radii}\label{co:sec}

We use the digit reductions of \cite{I}, Sections 4, 5 and 8, in
the balanced coordinates of \cite[Section~3]{VI}. The relevant
regular points belong to the summation variable. They can remain
separated after reduction even when the two eigenvalues of the
companion matrix coincide modulo the prime.

For $s_7$ take $(p,\kappa)=(7,3)$ and for $s_{10}$ take
$(p,\kappa)=(5,4)$. Let $A(x)$, for positive integral $x$, be
the sum of the corresponding weights
\[
 t_7(x,h)=\frac{(2x-h)!(2x-2h)!}{h!^2(x-h)!^3(x-2h)!},
 \qquad t_{10}(x,h)=\binom{x}{h}^4
\]
on $0\le h\le\lfloor x/2\rfloor$ and $0\le h\le x$, respectively,
with $A(0)=1$. Write $Z(x)=(1-\kappa x)A(x-1)/x$.
Take the transfer $T$ of \cite{I}, Theorem 8.1, sending the column
$(A(x),Z(x))^{\mathsf t}$ to its value at $px$. Put
\[
 (A_*(z),B(z))=(1,0)T(z/p),\qquad B_m=[z^m]B(z).
\]
All valuations below give $p$ value one.

\begin{theorem}\label{co:main}
For either exceptional Cooper pair and every $b\bmod(p-1)$,
\[
 \operatorname{rad}\!\left(\sum_{\substack{m\ge0\\ m\equiv b\bmod(p-1)}}
          B_m z^m\right)=p^{-1/(p-1)}.
\]
This remains true for any nonzero polynomial weight in $m$
over $\mathbb Q_p$, and the radius is at most this value for
any nonzero rational weight, with finitely many undefined terms
assigned arbitrarily. In particular none of the raw classes is
eventually a sequence of moments of a bounded measure on the units.
\end{theorem}

\subsection{An identity for high factorial coefficients}

For a polynomial in $u$, valuation means the minimum coefficient
valuation. Work with a finite list of integral linear polynomials
$\ell=\ell(u)$ with integer multiplicities $d_\ell$ and
$\sum d_\ell\ell=0$. Use the aligned logarithm of \cite[Section~4]{I},
\[
 g(x)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}
  \left(\sum_{a=1}^{p-1}a^{-i}\right) S_i(x),\qquad
 S_i(n)=\sum_{j=0}^{n-1}j^i
\]
with $S_i$ extended as a polynomial. Put
\[
 L(z,u)=\sum_\ell d_\ell g(z\ell/p),\quad
 E(z,u)=\exp L(z,u),\quad
 \beta(u)=\frac{\sum_\ell d_\ell\ell^p}{p}\bmod p.
\]
The last quotient is integral by Frobenius in characteristic $p$.

\begin{lemma}\label{co:digit}
For $p\ge5$, $1\le k<p$, $a\ge2$ and $N=kp^a$, one has
\[
 m![z^m]E\in\mathbb Z_p[u]\quad(m\ge0),\qquad
 N![z^N]E\equiv\beta(u)^{kp^{a-1}}\pmod p.
\]
\end{lemma}
\begin{proof}
In the ring of series $\sum_{m\ge0}f_m z^m/m!$ with integral
polynomial coefficients $f_m$, products use binomial coefficients,
and differentiation $D$ shifts the list. Both $L$ and $E$ lie in
this ring by the balanced factorial bound of \cite[Section~4]{I}.
We record the extra information for $L$. Even degrees and the
linear term vanish by oddness and balance. For odd $s\ge3$ the
power sum identity gives
\[
 [z^s]L=
 \frac{\sum_\ell d_\ell\ell^s}{p^s s(s-1)}
 \sum_{i\ge s-1}(-1)^{i-1}p^i
 \left(\sum_{a=1}^{p-1}a^{-i}\right)
 \binom{i-1}{s-2}\mathcal B_{i+1-s},
\]
where $\mathcal B_j$ are Bernoulli numbers with
$\mathcal B_1=-1/2$. Their valuation is at least $-1$ as proved
in the same section of \cite{I}. The terms after $i=s-1$ have
valuation at least $s$ in the inner sum, including $i=s$ since
$\mathcal B_1$ is integral. Consequently
$v_p(s![z^s]L)\ge v_p((s-2)!)-1$. At $s=p$ the first term yields
$p![z^p]L\equiv\beta$ since
$-(p-2)!\sum_{a=1}^{p-1}a^{1-p}\equiv1$ and the balanced
numerator is divisible by $p$. For $s\ge p^2$ the bound is
positive, hence $D^{p^2}L=0$ after reduction.

In the reduced ring every $p$th power equals the $p$th power
of its constant term. Indeed the $p$th power of a positive
divided monomial has factor $(mp)!/(m!)^p$, of positive valuation
by the factorial digit formula. Finite truncation proves the
assertion also for infinite sums. For any derivation $\partial$
on this ring, if $\partial f=Hf$ then
$\partial^p f=(H^p+\partial^{p-1}H)f$. To see this, iterated
Leibniz expansion at step $n$ associates to each partition of
$n$ labels the product of $\partial^{|C|-1}H$ over its blocks
$C$, times $f$. Differentiation either enlarges one block or
adds a singleton. At $n=p$ cyclic permutation cancels all
orbits except the one-block and all-singleton partitions.
Also $D^p$ and its iterated $p$th powers are derivations by
the binomial formula. Applying the identity with $D$, then with
$D^p$, gives
\[
 D^pE=(D^pL)E,\qquad
 D^{p^2}E=\big((D^pL)^p+D^{p^2}L\big)E=\beta^p E.
\]
Here $DL$ has zero constant. Iterating and taking the constant
term proves the formula.
\end{proof}

\subsection{Two local quotients in each row}

Set $z=px$, $\tau=1/x=p/z$, $u=h/x$. For the two rows the
lists $(\ell,d_\ell)$ in Lemma~\ref{co:digit} are respectively
\[
 \begin{split}
 s_7 &: (2-u,1),(2-2u,1),(u,-2),(1-u,-3),(1-2u,-1),\\
 s_{10} &: (1,4),(u,-4),(1-u,-4).
 \end{split}
\]
They follow by splitting the factorials into complete $p$-blocks.
Let $\mathcal D P=a(u,\tau)P(u+\tau)-b(u,\tau)P(u)$, where
\[
 \begin{array}{c|ll}
 &a&b\\ \hline
 s_7 &(1-u)^2(1-2u)(1-2u-\tau)&2u^2(2-u+\tau)(2-2u+\tau)\\
 s_{10}&(1-u)^4&u^4 .
 \end{array}
\]
These are precisely the differences of \cite{I} after division
by $x^4$. Choose the following two roots $r_1,r_2$ of
$P_0(u)=a(u,0)-b(u,0)$,
\[
 \begin{array}{c|cc|l}
 &r_1&r_2&P_0(u)\\ \hline
 s_7&1/5&1&(1-u)(1-5u)\\
 s_{10}&1/2&(1+i)/2&(1-2u)(1-2u+2u^2).
 \end{array}
\]
Here $i^2=-1$ and $i\equiv3\bmod5$, given by simple root lifting.
In either row all listed roots are simple modulo $p$ by the
factorization.

For each $r$ define $E_r$ on $\mathbb Z_p[[u-r,\tau]]$ as the
$\mathbb Z_p[[\tau]]$-linear projection to the constant in $u$
modulo the image of $\mathcal D$. Indeed modulo $\tau$ subtract
the value at $r$ and divide by $P_0$, which is $u-r$ times a
unit locally. Subtract the full difference on this quotient and
divide the remainder by $\tau$. Repeating gives a decomposition
as a scalar series plus a difference. If their sum is zero,
reduction modulo $\tau$, evaluation at $r$ and cancellation of
$P_0$ force both the scalar and the primitive to be divisible
by $\tau$. Iteration gives uniqueness. In particular $E_r$
preserves integrality. Moreover
\[
 E_r((u-r)^m)\in\tau^{\lceil m/2\rceil}\mathbb Z_p[[\tau]] .
\]
Indeed assign weights $1,2$ to $u-r,\tau$. Dividing the
nonconstant part by $P_0$ loses one unit of weight. Replacing
multiplication by $P_0$ by $\mathcal D$ introduces terms of
weight at least one higher than that of the primitive, since
every shift replaces at least one $u-r$ by $\tau$, or there
is a coefficient factor $\tau$. Thus the successive scalar
contributions cannot decrease the initial weight.

For the balanced column use the following representatives
of $Z$ from \cite[Section~8]{I},
\[
 C_7(u,\tau)=\frac{28\tau u^2+(35-7\tau)u-8+2\tau}{9+3\tau},
 \qquad C_{10}(u,\tau)=-5(u-1/2)^2-1/4 .
\]
Write $v_j=E_{r_j}(C)$, using the representative of the row.
Then $v_1-v_2=pW(\tau)$ with $W$ a unit of
$\mathbb Z_p[[\tau]]$. The nonconstant terms in $u$ in both
representatives have a factor $p$, and the differences at
$\tau=0$ are $-28/9$ and $-5/4$, respectively.

\subsection{Digit descent at a singular factorial argument}

Let $S=EU$ be the digit multiplier for the first coordinate.
For $s_{10}$ use the average under $u\mapsto1-u$ of
\[
 U=\sum_{j=0}^{p-1}\prod_{l=1}^j
       \left(\frac{z(1-u)-l+1}{zu+l}\right)^4 .
\]
The aligned factor is invariant under this reflection. For $s_7$
the summand of $U$ at $j=0$ is one, and for $1\le j<p$ it is
\[
 \frac{(z(1-u))^{\underline j\,3}
       (z(1-2u))^{\underline{2j}}}
 {(zu+1)^{\overline j\,2}
       (z(2-u))^{\underline j}
       (z(2-2u))^{\underline{2j}}},
\]
where $q^{\underline j}$ and $q^{\overline j}$ denote falling
and rising factorials, and a trailing exponent means the power
of the whole factorial. This follows by dividing $t_7(px,ph+j)$
by $t_7(px,ph)$. At $u=1$ one must first cancel the factors
containing $2-2u$. Removing the initial factors $z$ and,
when $2j>p$, the factors at index $p$, gives
\[
 z^2\,\frac{(1-u)^2(1-2u)}{2(2-u)}
 \left(\frac{1-2u-\tau}{2-2u-\tau}\right)^{\mathbf1_{2j>p}}
        \times \text{a product of integral unit factors}.
\]
The unit factors and their inverses have integral polynomial
coefficients in $u$ as series in $z$. For the exponent one
the fraction involving $\tau$ is singular at $u=1$.
The following quotient calculation avoids its evaluation there.

Put $F=(1-u)^2(1-2u)/((2-u)(2-2u-\tau))$. For a polynomial
$P$ use the replacement
\[
 F(1-2u-\tau)P(u)\longmapsto 2u^2P(u-\tau).
\]
For the exponent zero write $(2-2u-\tau)=(1-2u-\tau)+1$.
The remaining expression $FP$ is reduced by division of $P$
by $1-2u-\tau$, using for the constant remainder
\[
 F\longmapsto (2-3C_7)/7-u
             =\frac{2(1-4u-2\tau u^2)}{3+\tau}.
\]
These replacements are the two bracket identities for $B(h)/x$
in \cite[Section~8]{I}, after substitution of the formula for $Z$.
Thus $U$ is used only after this linear operation on the product
with $E$. More explicitly the entire product can be evaluated at
either root by replacing $F$ inside it by the functional rule
\[
 E_r(FP):=E_r\left(\frac{2u^2P(u-\tau)}{1-2u+\tau}\right).
 \tag{*}\label{co:star}
\]
The denominator is a unit locally at both roots. The rule gives
the required replacement on multiples of $1-2u-\tau$. For the
constant, apply $E_r$ to $\mathcal D(1/(1-2u+\tau))$.
The first term is $(1-u)^2(1-2u)$ and the second is
\[
 2u^2(2-u+\tau)+u^2+
              \frac{(3+\tau)u^2}{1-2u+\tau}.
\]
Subtracting proves exactly the constant rule. This argument
also covers $u=1$ without any pole evaluation.

Denote the resulting local scalar by $S_j(z,\tau)$ for $r=r_j$
and write $S_j=\sum_{m\ge0}s_{j,m}(\tau)z^m$. Then
\[
 m!s_{j,m}\in\mathbb Z_p[[\tau]],\qquad
 N!s_{j,N}\equiv\beta(r_j)^k\pmod{(p,\tau^3)}
 \quad(N=kp^a,\ a\ge2,\ 1\le k<p).
\]
Indeed every operator in the replacement is integral locally.
A positive digit contains a factor $z^2$ or $z^4$. At degree
$N$ multiplication by $N!$ therefore puts these terms in $p$
since $N!/(N-l)!$ contains $N$ for $1\le l\le N$.
For the aligned term Lemma~\ref{co:digit} applies. Modulo $p$,
$\beta(u)^{kp^{a-1}}-\beta(r_j)^k$ is divisible by
$(u-r_j)^{p^{a-1}}$, and its evaluation is divisible by $\tau^3$
by the weight bound. Direct substitution into the two lists gives
\[
 (\beta(r_1),\beta(r_2))=
 \begin{cases}
 (4,0)&s_7,\\
 (2,1)&s_{10}.
 \end{cases}
\]
Here one may use the reduced polynomial after the division by $p$,
so the second root of $s_{10}$ may be evaluated at $u=2$.

\subsection{Gluing and coefficient extraction}

The digit identities of \cite{I} give on an inner annulus
\[
 A_*(z)+v_j(\tau)B(z)=S_j(z,\tau),\qquad \tau=p/z .
\]
For clarity, in $s_7$ reduce finite truncations by the two
bracket identities and then by $\mathcal D$ to degree two.
The change to $1,C_7,u$ is invertible over $\mathbb Q_p(\tau)$.
\cite{I} proves that the third coefficient vanishes in the limit.
In $s_{10}$ use the symmetrized truncations of \cite{I} and reduce
by $\mathcal D$ to $1,C_{10}$. The rational rows before pole
removal have the same limit on a sufficiently thin annulus
$1<|x|_p<p^\epsilon$ as their polynomial parts. Indeed each
removed fraction has denominator $x-a$ with $|a|_p\le1$,
hence norm $|x|_p^{-1}$, and its residue tends uniformly to zero
by the bound $3D/80-O_p(\log(D+2))$ at truncation degree $D$
in \cite{I}. The polynomial parts converge there by their linear
degree bound and the same positive Gauss rate on the successive
differences. In $s_7$ the bound for the reduced degree-$D$ pieces
is $7D/20-O_p(1)$ in valuation with degree at most $2D+O(1)$
after clearing fixed factors, again sufficient for small $\epsilon$.
Thus evaluation after finite reduction gives the stated identity
by passage to the limit. The rule \eqref{co:star} is applied
coefficientwise before this passage. All these local expansions
converge for $|p|_p<|z|_p<p^{-1/(p-1)}$ by the factorial bound.

Subtracting gives
\[
 pB(z)=\sum_{m\ge0}c_m(\tau)z^m,\qquad
 c_m=(s_{1,m}-s_{2,m})/W,\qquad m!c_m\in\mathbb Z_p[[\tau]] .
\]
Uniqueness of Laurent expansions on the overlap identifies
the Taylor coefficients, giving the asserted lower radius bound.
For $N=kp^a$ with $1\le k<p$, take $l=0$ and $a\ge2$,
or $l=2$ and $a\ge3$. Coefficient extraction yields
\[
 p^{1-l} N!B_{N-l}\equiv
 (\beta(r_1)^k-\beta(r_2)^k)[\tau^l]W^{-1}\pmod p.
\]
Indeed the term with $m=N+h$ has valuation at least
$h+v_p(N!)-v_p((N+h)!)$ after this normalization.
For $-l\le h<0$ this is at least $a-l$, so we use $a\ge3$
for $l=2$. For $h>0$ the factorial digit formula gives the
lower bound $h-(h+k-1)/(p-1)$. This is positive for $h\ge2$,
and for $h=1$ use $p\nmid N+1$ directly. The term $h=0$
now gives the congruence.

For $s_7$, take $l=0$ and $1\le k\le6$. All six residues are
nonzero. For $s_{10}$ the same choice works for $k=1,2,3$.
For class zero use $k=l=2$. To compute $W$ put
$q=(u-1/2)^2$ and $R(f)=(f-f(r))/P_0$.
In this row $a,b$ do not involve $\tau$. Setting
$f_1=(1-u)^4R(q)'$ and expanding $\mathcal D R(q)$ to order
two gives
\[
 E_r(q)=q(r)-\tau f_1(r)+\tau^2(1-r)^4
 \big(R(f_1)'(r)-R(q)''(r)/2\big)+O(\tau^3).
\]
This uses the first-order expansion on $f_1$ for the second
term. Substitution gives the triples
$(0,1/16,3/64)$ and $(-1/4,-1/4,-1/8)$,
respectively. Thus
$W=-(1/4+5\tau/16+11\tau^2/64)+O(\tau^3)$,
so $[\tau^2]W^{-1}$ is a unit. Since $2^2-1=3$ this supplies
the missing class.

On each chosen subsequence we have exactly
\[
 v_p(B_{N-l})=l-1-v_p(N!).
\]
Dividing by $N-l$ and using $v_p(N!)=(N-k)/(p-1)$ proves the
matching upper bound. For a nonzero polynomial weight factor
out its order of vanishing at $-l$. Its remaining value tends
to a nonzero constant and the removed factor costs only $O(a)$.
A polynomial is bounded on the nonnegative integers, giving
the reverse radius inequality. For a rational weight clear
its denominator, again a bounded polynomial. Finally moments
of a bounded measure on the units are bounded for either sign
of the exponent. This proves Theorem~\ref{co:main}.

\subsection{Projective radii inside the raw disc}

Division can introduce poles before either entry reaches the boundary of its disc of convergence. In the two exceptional Cooper cases the first such poles determine the radius of the quotient.

\begin{theorem}\label{co:projective}
Let $R=B/A_*$ in the two exceptional Cooper pairs. Then
\[
 \operatorname{rad}(R)=
 \begin{cases}
 7^{-1/3}&s_7,\\
 5^{-2/5}&s_{10}.
 \end{cases}
\]
The quotient has poles on the corresponding circle, inside the
common disc of convergence of the raw row.
\end{theorem}
\begin{proof}
The same argument as for $pB$ applies to $pA_*$ by using
$(v_1 S_2-v_2 S_1)/W$. For either entry $Y$ it gives
\[
 v_p([z^n]Y)\ \ge\
 -1+\min_{m\ge n}\{m-n-v_p(m!)\}.
\]
For $1\le n<p$ this is at least $-1$, since for $m\ge p$
one has $m-v_p(m!)\ge p-1$ by the digit formula.
For every $n$ it is at least $-1-n/(p-1)$.
The coefficients at $n=1,2$ vanish by \cite{I}, Theorem 8.1.

At $p=5$, $n=5$, all $m>5$ terms vanish after multiplication
of the row by $5\cdot5!$, since
$m-5+1-v_5(m!)>0$ for $m>5$. For $m=5$ only the aligned
part survives in $5!s_{j,5}(0)$ modulo five, giving
$\beta(r_j)$ by the proof of Lemma~\ref{co:digit}
at its first differentiation step. They differ, and
$v_1(0)\equiv v_2(0)\not\equiv0\bmod5$. Therefore both
entries have valuation $-2$ at $n=5$.

At $p=7$, $n=3$, only $m=3$ contributes modulo seven to the
row multiplied by seven, by the same factorial bound. We
detail the cubic digit calculation at $\tau=0$. Write
$H_j=\sum_{1\le a\le j,\,7\nmid a}a^{-1}$, with $H_0=0$,
and $F_2=\sum_{a=1}^6 a^{-2}$. For $r=r_1,r_2$ the aligned
term contributes
\[
 -\frac{F_2}{42}\big((2-r)^3+(2-2r)^3-2r^3-3(1-r)^3-(1-2r)^3\big)
 \pmod7
\]
by the power sum formula above. The $j$th positive digit
contributes
\[
 \frac{r^2}{j^2}
 \left(\frac{2-2r}{1-2r}\right)^{\mathbf1_{2j<7}}
 \big((2r-1)H_{j-1}+H_{2j-1}-2rH_j\big).
\]
Indeed the leading $z^2$ coefficient uses
\eqref{co:star} at $\tau=0$ and the remaining factorial
constants give $(j-1)!^2/j!^2$. The coefficient of $z$
relative to those unit factors is the sum of their logarithmic
derivatives. The length $j$ falling products give
$(2-r-3(1-r))H_{j-1}$, the length $2j$ products give
$(2-2r-(1-2r))H_{2j-1}$, and the rising denominator gives
$-2rH_j$. This gives the residues
\[
 \begin{array}{c|r|rrrrrr|r}
 r&\text{aligned}&1&2&3&4&5&6&\text{sum}\\\hline
 1/5&4&6&1&5&6&5&6&5\\
 1&0&0&0&0&0&2&6&1 .
 \end{array}
\]
Again the two values differ and the common reduction of $v_j(0)$
is nonzero. Thus the two cubic coefficients have valuation $-1$.

Set $(d,\alpha)=(3,1/3)$ or $(5,2/5)$ respectively.
The bounds above give $v_p([z^n]Y)+n\alpha>0$ at all
positive $n\ne d$. For the tail this uses $n\ge7$ in both
cases, and at $p=5$, $n=6$ use integrality of the valuation
to round $-1-6/4$ up to $-2$.
Choose $\pi$ in a finite extension with valuation $\alpha$.
The scaled series are restricted and reduce to
\[
 A_*(\pi t)\equiv 1+at^d,\qquad B(\pi t)\equiv bt^d
\]
in the residue field, with $a,b$ nonzero.
The inverse of the first series has integral formal coefficients.
The reduced quotient $bt^d/(1+at^d)$ has nonzero coefficients
at all positive multiples of $d$. Consequently the scaled
Taylor radius is one. To see the poles, the first series has
exactly $d$ zeros counted with multiplicity on the closed unit
disc by one-variable Weierstrass preparation. All have norm one
by its reduction, and the second series is a unit at each by
the displayed formula. This proves the assertion.
\end{proof}

\subsection{A first radius bound at the double critical point}\label{co:d}

For row $\mathrm D$ at five write $(A_*,B)=(1,0)T(z/5)$
in the homogeneous basis of \cite{I}, Theorem 6.1.
This time the leading summation polynomial also has a double
root modulo the prime. The following estimate separates this
case from the preceding two.

\begin{theorem}\label{co:double}
For every $n\ge0$,
\[
 v_5([z^n](A_*,B))\ge -(n+21)/16.
\]
In particular the radius of each series is at least $5^{-1/16}$.
\end{theorem}
\begin{proof}
Use the summand $\binom xh^2\binom{x+h}h$ of \cite[Section~6]{I},
with $u=h/x$, $X=u-2$, $z=5x$ and $\tau=1/x$. Its aligned
logarithm is $L$ above with the list
$(1,1),(1+u,1),(u,-3),(1-u,-2)$.
Give $z,X,\tau$ weights $1,5,15$, respectively, adding $16v_5$
of a scalar coefficient. This is compatible with $z\tau=5$.
We first show that every term of $\exp L$ has nonnegative
weight.

Write $L_s=[z^s]L$, $F_j=\sum_{a=1}^4a^{-j}$ and
$H_s=1+(1+u)^s-3u^s-2(1-u)^s$. For odd $s\ge3$ the
power sum formula used in Lemma~\ref{co:digit} gives
\[
 L_s=\frac{H_s}{s(s-1)}
 \left(-F_{s-1}/5+O(5)\right).
\]
Indeed the term $i=s$ is divisible by five inside the parentheses
because $F_s\equiv0\bmod5$, and the subsequent terms use
$v_5(\mathcal B_j)\ge-1$. Thus the scalar in front of $H_s$
has valuation at least $-d_s$, where
$d_s=v_5(s(s-1))+\mathbf1_{4\mid(s-1)}$.
At $s=11$ use instead $d_{11}=0$ since $F_{10}\equiv0\bmod25$.
The two constant terms at $X=0$ satisfy
\[
 L_3(2)\equiv1\pmod5,\qquad 5L_{15}(2)\equiv1\pmod5
\]
by $F_2\equiv20$, $F_{14}\equiv15\bmod25$ and
$H_3(2)\equiv H_{15}(2)\equiv1\bmod5$.

Subtract the logarithm $\sum_{j\ge0}z^{3\cdot5^j}/5^j$.
Its exponential is integral since it equals
$\prod_{5\nmid m}(1-z^{3m})^{-\mu(m)/m}$ for $m\ge1$,
where $\mu$ is the M\"obius function. Taking logarithms verifies
this product by summing $\mu(m)$ over divisors prime to five,
and the binomial coefficients for $5$-adic integral exponents
are integral by approximation with ordinary nonnegative integers.
We check that every monomial in the remaining logarithm has
weight at least four. At $s=3,15$ the constant terms were handled
above and positive $X$-degrees gain at least five units of weight,
so even $15-16+5=4$ suffices. The subtracted terms with $j\ge2$
have weight $3\cdot5^j-16j>4$.
For other $s$ it suffices that
\[
 \min_m\{16v_5([X^m]H_s)+5m\}\ge 4+16d_s-s.
\]
For the remaining odd $s<53$ with positive right side, the checks are
\[
 \begin{array}{c|rrrrrr}
 s&5&9&13&17&21&25\\ \hline
 \text{left side}&31&15&15&21&31&32\\
 \text{right side}&31&11&7&3&15&27 .
 \end{array}
\]
For example, $d_{17}=1$. At $s=17$ the constant term is divisible
by $25$, the linear coefficient has valuation one, and the
coefficients in degrees two through four are divisible by $5$.
Every higher degree has weight at least $25$. Hence the minimum
is $16+5=21$.
These use $[X^m]H_s=\binom sm(\mathbf1_{m=0}
+3^{s-m}-3\cdot2^{s-m}+2)$ for odd $s$.
For $53\le s<125$ one has $d_s\le3$.
For $5^j\le s<5^{j+1}$ and $j\ge3$ use
$4+16(j+1)\le5^j$, true at $j=3$ and preserved by induction.
This proves the weight assertion. Exponentiating the remaining
logarithm preserves nonnegative weight since $16v_5(n!)\le4n$.

The full digit multiplier is $\exp L$ times
\[
 \sum_{j=0}^4
 \frac{((z(1-u))^{\underline j})^2(z(1+u)+1)^{\overline j}}
      {((zu+1)^{\overline j})^3}.
\]
The second factor has integral coefficients, hence nonnegative
weight. In the summand quotient the scaled difference is
\[
 \mathcal D P=(1-u)^2(1+u+\tau)P(X+\tau)-u^3P(X).
\]
At $\tau=0$ it multiplies by $-X^2-5X-5$. In
$\mathcal D(X^j)$ the degree in $X$ is at most $j+2$,
its leading coefficient is $-1+(j+1)\tau$, and every term has
weight at least $5(j+2)$. Indeed a shift replacing an $X$ by
$\tau$ gains ten, and the explicit $\tau$ in the multiplier
gains fifteen. The constant and linear terms in the unshifted
quadratic multiplier have a factor five. Solving for $X^{j+2}$
uses a geometric series of nonnegative weight, so descent to
$1,X$ never decreases weight.

Write the resulting row as $R_0+R_1 X$. These reductions compute
the Laurent expansions of \cite[Section~6]{I}. To justify passage
to the infinite sum, reduce by original homogeneous degree $d$
one piece at a time. The coefficients in $z^d$ before reduction
have valuation at least $-v_5(d!)$ by the factorial bound.
Reduction at infinity is integral in $\tau$ by the unit pivot.
Thus a contribution to $z^n$ costs at least
$d-n-v_5(d!)$, tending to infinity with $d$. On
$5^{-1}<|z|_5<5^{-1/4}$ the entire Laurent sum converges,
since $|\tau|_5<1$ and $v_5(d!)\le d/4$.
The moving-pole cancellation in \cite{I} identifies its row
with the Taylor expansion there. Explicitly the positive
integer poles have zero total residue, their geometric expansions
in $1/x$ converge for $|x|_5>1$, and their residue bounds in
\cite[Section~6]{I} tend uniformly to zero. Hence taking
polynomial parts or canceling the poles in the full sum gives
the same coefficients. By the first moment identity of that
section, $X$ represents the row $(-7/5,1/5)$. Consequently
\[
 (A_*,B)=(R_0-7R_1/5,R_1/5).
\]
Nonnegative weight gives bounds $-n/16$ and $-(n+5)/16$
for the two reduced coefficients of $z^n$. The final change of
basis loses at most one valuation unit, proving the claim.
\end{proof}

The loss of one power of five in the first moment is visible
at the fifth coefficient. In degree four a contribution from
the next homogeneous degree cancels the apparent denominator.
This distinction determines the first poles of the quotient.

\begin{theorem}\label{co:dproj}
For $(\mathrm D,5)$ the Taylor radius of $B/A_*$ is exactly
$5^{-1/5}$. The quotient has five simple poles on that
circle over $\mathbb C_5$, forming one conjugacy class over
$\mathbb Q_5$. Each generates a totally ramified quintic extension.
\end{theorem}

\begin{proof}
Continue with $X=u-2$, $\tau=5/z$ and $R_0,R_1$ from the
preceding proof. Let $U$ be the sum of five digit factors multiplying
$\exp L$, and let $[P]$ denote reduction of a polynomial $P$ to
the basis $1,X$ by $\mathcal D$. This reduction preserves
integrality in $\mathbb Z_5[[\tau]]$.
For a coefficient $[z^n]R_i$ with $n\le5$, degrees $d\ge6$
before reduction contribute zero modulo five. Indeed
$d-n-v_5(d!)\ge1$ except possibly at $d=6,n=5$, by
$v_5(d!)\le(d-1)/4$, and the coefficient of degree six
before reduction is integral. To see the latter, $L$ starts
in degree three, $L_3$ is integral, its even terms vanish,
and $[z]U=0$.

Through degree five, set aside $z^5L_5$. The rest is
$U(1+z^3L_3)$, with $L_3\equiv H_3\pmod5$ by the formula
in the preceding proof. Since these terms are integral, only
$\tau=0$ can contribute modulo five. There $X^2=-5X-5$, so
we calculate in $\mathbb F_5[X,z]/(X^2,z^6)$. The result is
\[
 U(1+z^3H_3)=1+(4+3X)z^4+(1+2X)z^5 .
\]
For an explicit multiplication start with $c_0=1$ and sum
$c_0,\ldots,c_4$ to obtain $U$. For $1\le j\le4$ use
\[
 c_j=c_{j-1}(z(1-u)-j+1)^2(z(1+u)+j)
 \sum_{k=0}^5 \binom{k+2}{2}(-zu)^k j^{-3-k},
 \qquad H_3=6-3X-3X^2 .
\]

The omitted term is $L_5=\lambda H_5/100$ with
$\lambda\equiv1\pmod5$ since $-F_4\equiv1\pmod5$. Directly,
\begin{align*}
 H_5&=150+175X+50X^2-10X^3-5X^4,\\
 [H_5]&=150+100X+(645+465X)\tau+O(5\tau^2).
\end{align*}
For the second line successively subtract multiples of
$\mathcal D(X^j)$ for $j=2,1,0$, using the inverse leading
coefficient $-1-(j+1)\tau$ modulo $\tau^2$. Every coefficient
of the remainder is divisible by five since $H_5$ is.
Substitution of $\tau=5/z$ thus contributes only in degrees
four and five modulo five. In degree four the coefficient of
$X$ is $5\cdot465/100\equiv2$, canceling $3$. In degree
five it is $100/100=1$. Both scalar coefficients are integral.
Consequently $R_0$ is integral through degree five and
$R_1\equiv3z^5\pmod{(5,z^6)}$. Returning to the original
basis gives
\[
 [z^n](A_*,B)\in\mathbb Z_5^2\quad(0\le n<5),\qquad
 5[z^5](A_*,B)\equiv(4,3)\pmod5 .
\]

Choose $\pi^5=5$. For $6\le n\le9$ the lower bound in
Theorem~\ref{co:double} rounds up to $-1$. For $n\ge10$,
$n/5-(n+21)/16>0$. Hence the scaled series are restricted
and reduce to $1+4t^5$ and $3t^5$ in $z=\pi t$. Weierstrass
preparation gives five denominator zeros counted with multiplicity
on $|t|_5=1$, none canceled by the numerator. On the open
unit disc the denominator has a convergent inverse by the
geometric series. The preparation polynomial over
$\mathbb Q_5(\pi)$ shows that the zeros in the original
coordinate are algebraic. Each has valuation $1/5$, so its
ramification index over $\mathbb Q_5$ is divisible by five.
Every conjugate is again a zero on the same circle, since
the coefficients of $A_*$ belong to $\mathbb Q_5$.
Thus there are at least five distinct zeros and exactly five
with multiplicity. This forces one conjugacy class, degree
and ramification index five, and simplicity.
\end{proof}

\subsection{Cubic moments at the double critical point}

For row D at five the two critical points coalesce after reduction. To measure the resulting denominator loss we retain the cubic terms in the local moments.

\begin{theorem}\label{co:dsharp}
For $(\mathrm D,5)$ both $A_*$ and $B$ have Taylor radius one.
In fact $5A_*,5B\in\mathbb Z_5[[z]]$ and the common
denominator five cannot be improved for either entry.
\end{theorem}

The quadratic vanishing in the leading difference suggests
an integrating factor with a cubic logarithm. Its exponential
need never be evaluated. Integration by parts for the cubic
defines two moments, and the resulting products of arithmetic
progressions supply the extra valuation needed for the sharp
bound. We first take care of the part of the aligned multiplier
that is constant in $X$.

\begin{lemma}\label{co:constantD}
At $u=2$ the exponential of $L$ belongs to $\mathbb Z_5[[z]]$.
\end{lemma}
\begin{proof}
Write $v=v_5$, let $s\ge3$ be odd and put $q=s-1$.
Denote by $V(q)$ the Volkenborn average of $x^{-q}$ on
the units, with denominator $5^h$ at level $h$. Expanding on
$x=a+5t$, $1\le a\le4$, gives
\[
 V(q)=\frac15\sum_{a=1}^4\sum_{j\ge0}
      \binom{-q}{j}5^j a^{-q-j}\mathcal B_j,\qquad
 L_s=-\frac{V(q)}{sq}H_s .
\]
The latter equality follows from the power sum formula of
Lemma~\ref{co:digit} by putting $i=q+j$.

Here are precise continuity bounds on the two branches.
Write $\omega(a)$ for the Teichm\"uller lift. For
$q\equiv l\bmod4$, $l=0,2$, replace $x^{-q}$ on each class by
\[
 \omega(a)^{-l}\sum_{j\ge0}\binom{-q}{j}
       \big((a+5t)/\omega(a)-1\big)^j.
\]
The $j$th term after averaging and dividing by five has
coefficient valuations in the polynomial variable $q$ at least
$j-v(j!)-2$. This uses $v(\mathcal B_i)\ge-1$.
For $j=1,2$ the bound improves by one because the first
three Bernoulli numbers are integral. These expansions follow
also by binomial expansion about $a$ in the preceding convergent
formula. Thus
\[
 V(q)=C_l+q W_l(q),\qquad C_0=4/5,\quad C_2=0,
\]
where $W_l$ is restricted integral and its nonconstant coefficients
are divisible by five. Indeed $j=1$ gives only a linear term in
$V$ and $j-v(j!)-2\ge1$ for $j\ge3$.

Put $I_s=sL_s(2)$, using $I_s=0$ at $s=1$ and all even
indices. We claim
\[
 I_s\in\mathbb Z_5,\qquad
 I_{5s}-I_s\in 5^{1+v(s)}\mathbb Z_5\quad(s\ge1).
\]
For $l=2$ use $I_s=-W_2(q)H_s(2)$ and
$H_s(2)=3^s-3\cdot2^s+3$. The two units raised to the
power $4s$ are one modulo $5^{1+v(s)}$, and the change in
$W_2$ has the required divisibility as well.
For $l=0$ the expression $H_s(2)/q$ is the restricted series
\[
 \sum_{j\ge1}\frac{3\log^j(3)-6\log^j(2)}{j!}q^{j-1}
       \ \in\ 25\mathbb Z_5\langle q\rangle .
\]
For $j=1$ use $3^4\equiv4^4\bmod25$, and for $j\ge2$ use
$j-v(j!)\ge2$. Thus $I_s$ for $s>1$ on this branch is
a restricted series in $q$ divisible by five. This proves the
claim including the exceptional comparison $s=1$.

For completeness the claim factors the exponential into
$\prod_{n\ge1}(1-z^n)^{-e_n}$, where
$ne_n=\sum_{d\mid n}\mu(n/d)I_d$ by formal logarithms.
If $n=5^h m$ with $5\nmid m$ and $h>0$, pair the two
divisors with five-parts $5^h,5^{h-1}$ for every divisor of
$m$. The claim makes the sum divisible by $5^h$. Thus each
$e_n$ is integral, which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{co:dsharp}]
Keep $v=v_5$, $q=s-1$ for odd $s\ge3$ and $V(q)$ as
in Lemma~\ref{co:constantD}. Fix a rational $0<r<1/16$ and
use the Laurent Gauss valuation
$v_r$ giving $z$ valuation $r$ and $\tau=5/z$ valuation
$b=1-r$. Work in its complete Laurent series algebra, where
the weighted coefficients tend to zero at both ends. For
the variable $X$ use weight $a_0=b/3$, so that $X^m$
contributes $ma_0$ to the valuation. The output space
spanned by $1,X$ uses this same weight.

\paragraph{Isolation of the cubic.}
Put $h(z)=5[X^3]L$. We claim a formal factorization
\[
 U\exp L=V_*(z,X)\exp(h(z)X^3/5),\qquad
 h\in z^5\mathbb Z_5[[z]],\qquad V_*\in\mathbb Q_5[X][[z]],
\]
where each coefficient $[z^d]V_*$ has nonnegative weight in
$X$ alone. The digit factor $U$ is integral and
Lemma~\ref{co:constantD} handles the exponential of the
constant term in $X$. We check the remaining logarithm.
For $m\ge1$, $m\ne3$, the term $X^m[X^m]L_s$ has
weight strictly greater than $1/4$ even without the
contribution of $z^s$. Indeed for $m=1$
the coefficient up to sign is
\[
 \frac{V(q)}q\big(3^q-3\cdot 2^q+2\big).
\]
It is integral by the two branches above, using divisibility
of the parentheses by $5^{1+v(q)}$ if $4\mid q$.
For $2\le m\le s$ the coefficient is
\[
 -\frac{V(q)}{m(m-1)}\binom{s-2}{m-2}
       \big(3^{s-m}-3\cdot2^{s-m}+2\big).
\]
Its valuation is at least $-1-v(m(m-1))$. At $m=2,5,6$
improve this by one since the parentheses vanish modulo
five when $4\mid q$, and otherwise $V(q)$ is integral.
For $m=3$ the bound $-1$ suffices to give integrality
of $h$, and the term with $s=3$ vanishes since $H_3$
has degree two. For the other indices use $a_0>5/16$.
The bounds are $ma_0$ at $m=1,2$, at least $ma_0-1$
at $m=4,5,6$ and at least
$ma_0-1-\lfloor\log_5 m\rfloor$ at $m\ge8$.
For $m=7$ use $7a_0-1$ directly. All exceed $1/4$.
This proves the claim by $v(n!)\le n/4$. We make no
convergence assertion for the isolated exponential before
applying the cubic moments.

\paragraph{An exact change of the difference.}
Put $A(X)=(1-u)^2(1+u+\tau)$, $C(X)=u^3$, $u=2+X$,
and $\partial=d/dX$. In the algebra of weight $a_0$ set
\[
 f=\log\frac{A(X)}{C(X+\tau)}
 =\log(3/8)+2\log(1+X)
   +\log(1+(X+\tau)/3)-3\log(1+(X+\tau)/2).
\]
Put $c_0=[X^2]f|_{\tau=0}$, a unit since the ratio at
$\tau=0$ differs from one by $-(X^2+5X+5)/(2+X)^3$.
Define
\[
 F=\frac1\tau\int_0^X f(t)\,dt+
  \sum_{k\ge1}\frac{\mathcal B_k\tau^{k-1}}{k!}
       \big(\partial^{k-1}f(X)-\partial^{k-1}f(0)\big),
 \quad Q=\frac{c_0X^3}{3\tau},\quad W=\exp(F-Q).
\]
We verify that $F-Q$ has weight strictly greater than $1/4$.
For $k\ge1$ the degree $m\ge1$ term has weight at least
\[
 (k-1)b+ma_0+v(\mathcal B_k)-v(k)-v(m).
\]
Indeed $[X^j]f$ for $j\ge1$ is an integral element divided
by $j$, and differentiation gives the additional integral
binomial factor $\binom{m+k-2}{k-1}$. Use $ma_0-v(m)\ge a_0$,
integrality for $k=1,2$, and $v(k)\le(k-1)/4$ for $k\ge3$.
In the primitive the first two coefficients of $f$ have
valuation at least $b$ by the displayed ratio at $\tau=0$.
The same holds for $[X^2]f-c_0$. For $m\ge4$ the bound is
$ma_0-b-v(m(m-1))$. At $m=5,6$ improve by $b$ since
$2+3^{1-m}-3\cdot2^{1-m}$ vanishes modulo five,
and replacing $3,2$ in the negative powers by
$3+\tau,2+\tau$ changes this expression by a multiple
of $\tau$ with integral coefficients.
For $m=4$ and $m\ge7$ the bound suffices directly.
All bounds tend to infinity with the indices.

The operator $\tau\partial$ increases weight by at least
$b-a_0>1/4$, so its exponential acts by translation. The
identity of power series for $t/(e^t-1)$ now gives
$F(X+\tau)-F(X)=f(X)$, first applying $\tau\partial$ to
$F$ to remove the constants. In particular
\begin{equation}\label{co:gaugeD}
 e^{Q(X+\tau)-Q(X)}W(X+\tau)C(X+\tau)=W(X)A(X).
\end{equation}
Here $Q$ alone has weight zero. Only its finite difference
is exponentiated.

\paragraph{The two cubic moments.}
Define a linear map $J$ on polynomials in $X$, with values in
the span of $1,X$, by
\[
 J(1)=1,\quad J(X)=X,\quad J(X^2)=0,\qquad
 J(X^m)=-\frac{\tau}{c_0}(m-2)J(X^{m-3})\quad(m\ge3).
\]
It annihilates $(\tau\partial+c_0 X^2)P$ and does not decrease
weight $a_0$, so extends continuously to restricted series
in this weight. We need a sharper bound for the isolated
cubic. For a restricted series $P$ of weight at least $w$
and every $k\ge0$ we have
\begin{equation}\label{co:cubicgain}
 \text{weight of }J(X^{3k}P)\ \ge\ w+kb+v(k!).
\end{equation}
Indeed for $P=X^m$ there are $k$ extra recursion factors
$m+1,m+4,\ldots,m+3k-2$, each accompanied by $-\tau/c_0$.
At every power $5^e$ at least $\lfloor k/5^e\rfloor$
of the factors are multiples because the step is three.
This gives $v(k!)$ in total. Linearity and continuity prove
the assertion for $P$.

Let $D_0=\tau\partial+c_0X^2$. On weight $a_0$ the two
terms increase weight by $b-a_0$ and $2a_0$, both greater than
$1/4$. We have
\[
 e^{D_0}P=e^{Q(X+\tau)-Q(X)}P(X+\tau).
\]
Indeed with an auxiliary variable $t$ the right side using
$t\tau$ instead of the shift $\tau$ satisfies
$\partial_t Y=D_0 Y$ and has initial value $P$. The
exponent has positive-degree coefficients in $t$ of weight
greater than $1/4$, so evaluation at one is legitimate.
By continuity $J(e^{D_0}P)=J(P)$. Apply this identity to
$WCP$ and use \eqref{co:gaugeD} to obtain
\[
 J(W\mathcal D P)=0 .
\]
The map $K:P\mapsto J(WP)$ on the span of $1,X$ is invertible.
Indeed $K-1$ strictly increases weight $a_0$ since $W-1$
does so and $J$ preserves the bound at $a_0$.
Consequently $K^{-1}J(WP)$ is the original polynomial
reduction for every polynomial $P$. It fixes the two basis
elements and kills all differences, and the polynomial
division pivots $-1+(j+1)\tau$ are units.

Consider now the coefficient of $z^d$ in the original
multiplier. For each $0\le k\le d/5$ its contribution,
including $z^d$, is
\[
 \frac{z^d X^{3k}}{5^k k!}P_{d,k}(X),\qquad
 P_{d,k}(X)=[z^d]\big(V_*(z,X)h(z)^k\big).
\]
The weight of $P_{d,k}$ is nonnegative. Applying
$K^{-1}J$ after multiplication by $W$, inequality
\eqref{co:cubicgain} gives a lower bound on the output
weight of
\[
 dr-k-v(k!)+kb+v(k!)=(d-k)r\ge4dr/5 .
\]
Thus the reduced homogeneous pieces have nonnegative weight
and sum in the Laurent Gauss valuation $v_r$.
Their Laurent coefficients agree
term by term in the limit with those identified in the proof
of Theorem~\ref{co:double}. Indeed at any fixed Laurent
degree $n$ the same bound $d-n-v(d!)$ tends to infinity,
independently of the Gauss weight, and the pivots use their
same geometric series. For every $n\ge0$ we obtain
\[
 v([z^n]R_0)\ge-nr,\qquad v([z^n]R_1)\ge-nr-b/3.
\]
Sending $r$ to zero and using integer valuations gives
$R_0,R_1\in\mathbb Z_5[[z]]$. The constant change of basis
proves the stated denominator bound. The fifth coefficients
in Theorem~\ref{co:dproj} give equality, and both radii are
at least one.

\paragraph{The upper bound for each entry.}
Write $S(z)=T(z/5)$ and
\[
 L_0(t)=\begin{pmatrix}
 (11t(t+1)+3)/(t+1)^2 &t^2/(t+1)^2\\1&0
 \end{pmatrix},\qquad M(z)=L_0(z+4)\cdots L_0(z).
\]
\cite{I}, Theorem 6.1, gives
\[
 S(z)=\begin{pmatrix}A_*(z)&B(z)\\-B(-z)&A_*(-z)\end{pmatrix},
 \qquad \det S=1,\qquad
 S(z+5)=M(z)S(z)L_0(z/5)^{-1}.
\]
Here $A(4)=1251\equiv1\bmod5$ and the recurrence parameter
is $-1$. The two entries of the first column of the shift are
\[
 \binom{A_*(z+5)}{-B(-z-5)}
   =\left(\frac{z+5}{z}\right)^2
       M(z)\binom{B(z)}{A_*(-z)}.
\]
Both $M_{11}$ and $M_{22}$ are nonzero rational functions,
as seen at positive real $z$. If either Taylor radius exceeded
one, one of these two equations would give a meromorphic
extension of the other entry to a disc of radius greater than
one. The extension has only finitely many poles there, coming
from rational factors. The shift and determinant identities
persist by clearing denominators.

At each $z=-1+5k$ for a nonzero integer $k$ both rational
factors in the shift are regular and invertible. Thus a pole
of $S$ at $-1$ would propagate backwards indefinitely, and
one at $4$ would propagate forwards indefinitely. Both are
impossible. The determinant identity then gives invertibility
at these two points. It would follow that $M$ is regular
at $-1$, whereas $L_0(z)$ has a pole there and all other
factors of $M$ are regular and invertible there except
$L_0(z+1)$. To check the product even at this exceptional
factor, the second row of $L_0(z+1)L_0(z)$ is the first
row of $L_0(z)$, which has a pole. The other three factors
are invertible there. This contradiction proves the two upper
bounds.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.9cm,
 b/.style={rounded corners=2pt,draw=dpine,fill=dpine!5,align=center,
 font=\footnotesize,minimum height=1.16cm,text width=4.12cm},
 r/.style={b,draw=dink,fill=dpine!12,thick},
 edge/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[b](a) at (0,0) {First bound\\Theorem~\ref{co:double}};
\node[b](b) at (1,0) {Constant term\\Lemma~\ref{co:constantD}};
\node[b](c) at (2,0) {Cubic integration\\Equation~\eqref{co:cubicgain}};
\node[b](d) at (0,1) {Fifth coefficients\\Two nonzero residues};
\node[b](e) at (1,1) {Optimal denominator\\Integrality after scaling};
\node[b](f) at (2,1) {Shift and reflection\\\cite{I}, Theorem 6.1};
\node[r](g) at (0,2) {Five simple poles\\Theorem~\ref{co:dproj}};
\node[r](h) at (1,2) {Two radii equal to one\\Theorem~\ref{co:dsharp}};
\node[b](j) at (2,2) {Pole at minus one\\Five-step product};
\foreach \u/\v in {a/d,b/e,c/e,d/e,d/g,e/h,f/j,j/h}
 \draw[edge] (\u)--(\v);
\end{tikzpicture}
\caption{The double critical point in row D. The pole in the
step product bounds the radii from above. The five poles of
the quotient come from a separate argument.}
\end{figure}
\section{Growing precision and the first transition of the digit counts}\label{dig:section}
We return to the original digit problem from a different direction.
The inverse theorems ask how much exact information a restricted
family of observations retains. In a finite computation one can
also ask how many seeds remain distinguishable from zero as the
required precision grows with their length. Here the input is
the digit product itself. The argument does not require the
analytic inversion above, so the ramified row can be included.

We address the growing-precision question of \cite[Section~16]{III} \cite{III}.
The main term for fixed precision persists in a quantitative range. At its
first possible boundary a second law appears. We work with a fixed prime
$p\ge5$ and any one of the fifteen rows. All estimates below are uniform
in the additional height $b\ge0$. We use the digit-matrix theorems of
\cite{III} as inputs, recording the precise properties needed below.

\subsection{Conventions and local weights}

Take the parameters $(e,\alpha,\beta,c,d_*)$ from the row table of
\cite{III}, with $\alpha,\beta$ denoting its $a,b_0$. In this section set
\[
 Q(x)=(2x+1)^{e-2}\bigl(\alpha x(x+1)+\beta\bigr),\qquad
 R(x)=cx^e+d_*x,\]
\[
 L(x)=\begin{pmatrix}Q(x)/(x+1)^e&-R(x)/(x+1)^e\\1&0\end{pmatrix}.
\]
The homogeneous rows have $d_*=0$, and the others are the Cooper rows.
Write $M_n(x)=L(x+n-1)\cdots L(x)$ with $M_0=I$, let $U_n(x)$
be its upper left entry, and set $U_{-1}=0$, $A(n)=U_n(0)$.
Use integers $s\ge1$, $b\ge0$, $h\ge1$. Let $\mathcal G$ consist of digits
$j$ with $p\nmid A(j)$, let $g=|\mathcal G|$, and call the complementary
digits $\mathcal Z$ marks. Digit zero is good. Assume $g<p$,
since otherwise every seed survives by the Lucas congruence.
Let $N$ count seeds $p^s\le m<p^{s+1}$ for which either the full series
$U_{p^bm}(p^{b+s}X)$ or its scalar value at $X=0$ survives modulo $p^h$.
For a series survival means some coefficient has valuation below $h$.
For the moment allow the scalar test only if $g>1$. Set $T=p-1$ for
the series and $T=g-1$ for the scalar.

Write $m=\sum_{i=0}^s d_i p^i$.
The lower matrices of \cite{III}, in order of increasing position $i<s$, are
\[
 H_i=B_{b+i,d_i}(x_i)C,\qquad
 x_i=\sum_{j=i+1}^{s}p^{j-i}d_j+p^{s-i}X .
\]
Here $B_{k,d}(x)=J_k M_{p^kd}(p^kx)J_k^{-1}$, with $M_n$ the shifted
companion product, $J_k=\operatorname{diag}(1,p^{-k\epsilon})$ and
$C=\operatorname{diag}(1,p^\epsilon)$. The parameter $\epsilon$ equals
one in the three Cooper rows and zero elsewhere. Put $e_1=(1,0)^{\mathsf t}$.
The series is
\[
 e_1^{\mathsf t}H_0\cdots H_{s-1}B_{b+s,d_s}(X)e_1.
\]
By the reduction of complete digit matrices and the one-digit nonvanishing
theorem in \cite{III} the terminal column is integral, with upper entry
nonzero modulo $p$ as a series, and upper entry $A(d_s)$ modulo $p$
on scalar evaluation.

Use the degree parameter $\sigma$ of \cite{III}. Explicitly, let
$L_j(Y)=A(j)/p+U'_j(0)Y\bmod p$ for $j\in\mathcal Z$.
If any $L_j$ is nonzero at a good digit, put $\sigma=1$.
Otherwise the row is homogeneous with $p\nmid c$ by the degree theorem
of \cite{III}, and
\[
 \sigma=\min_{j\in\mathcal Z}\min\bigl(e,v_{\rm G}(U_j(pX))\bigr)
 \in\{2,3\}.
\]
Here $v_{\rm G}$ denotes minimum coefficient valuation.
The digit estimates of \cite{III} (shifted valuation theorem and exact
minimum on a residue class) give the following facts. At a mark
$(H_i)_{11}$ is divisible by $p^\sigma$ and at a good digit it is
a unit modulo $p$, reducing to $A(d_i)$. At a positive digit the right
column of $B_{k,d}(x)$ belongs to $x^{e}\mathbb Z_p[[x]]^2$ in
homogeneous rows and to $x\mathbb Z_p[[x]]^2$ in Cooper rows.
For $\sigma=1$ the marked upper left entry after division by $p$
reduces to $L_{d_i}(x_i/p)$.

Here are finite definitions of two weights $a>0$ and $b_1\ge0$
independent of $h,s,b$. A pattern consists of either a single mark or
two consecutive marks. Place a good digit on the left of the pattern
and six good digits on the right, reading from low to high. Use the
product $F$ of the $H$ matrices from the left neighbor through the
first right neighbor, taking consecutive heights starting at eight,
the specified higher digits in the arguments, and zero remaining tail.
Set
\[
 M=\begin{cases}3&\sigma=1,\\2\sigma&\sigma\ge2.\end{cases}
 \qquad
 t=\min\{M,v_p(F_{11})\}.
\]
The weight of any class of patterns with their specified neighbors is
its number of digit assignments divided by $g^{\text{number of sites}}$,
including the marks among the sites. For $\sigma=1$ use only singletons
in defining $a,b_1$, and for $\sigma\ge2$ use both patterns.
Then $a$ is the weight at $t=\sigma$, and $b_1$ the weight at
$t=\sigma+1$. For $\sigma=1$ also let $J$ be the weight of consecutive
pairs at $t=2$. Define $W(z)$ by summing the weights times $z^{t-\sigma}$
over the patterns used for $a,b_1$, retaining only $t<2\sigma$.
In particular $W=a$ for $\sigma=1$.
Write
\[
 h-1=\sigma v+r,\qquad 0\le r<\sigma,\qquad
 C_h=\sum_{k=0}^r [z^k] W(z)^v,\qquad
 D_h(s)=Tg^s\binom{s}{v} C_h .
\]

\begin{theorem}[Uniform leading law and critical profiles]\label{dig:main}
If $(v+1)^{\sigma+1}/s$ is sufficiently small, then
\[
 \frac{N}{D_h(s)}=1+O_p\!\left(\frac{(v+1)^{\sigma+1}}s\right).
\]
If $v\to\infty$ with fixed $r$ and $v^{\sigma+1}/s\to\lambda<\infty$,
the quotient tends to
\[
 \begin{cases}
 \displaystyle\exp\!\left(\lambda\left(\frac{b_1+J}{a^2}-1\right)\right),
       &\sigma=1,\\[5pt]
 \displaystyle r!\sum_{d=0}^{\infty}
       \frac{(\lambda b_1^\sigma/a^{\sigma+1})^d}{(r+\sigma d)!},
       &\sigma\in\{2,3\}.
 \end{cases}
\]
For the scalar in row $(\eta)$ at five use $T=2$ and replace $h$ by
$h-1$ throughout the normalizing term and parameters when $h\ge2$.
At $h=1$ this scalar count is zero.
\end{theorem}

\subsection{Making the cost of a zero available locally}

Write $k=e$ in homogeneous rows and $k=2$ in Cooper rows, so
$k\ge\max(2,\sigma)$. Replace every lower zero matrix by
$\operatorname{diag}(1,p^k)$. At each positive lower digit followed by
$z$ lower zeros divide its right column by $p^{(k-\epsilon)z}$.
The product from the initial row is unchanged. Indeed each such positive
matrix together with its zeros has unchanged product, and initial zeros
fix the initial row. The argument at this digit is divisible by $p^{1+z}$.
Thus every modified matrix has integral entries and right column
divisible by $p^k$. The modified upper left entries are unchanged.
Below all costs of matrices are lower bounds on the valuations of
\emph{all} entries. This redistribution permits the estimates to apply
with arbitrary incoming coordinates.

Give a run of $L$ consecutive marks charge $L$ for $\sigma=1$ and
$\lceil L/2\rceil$ otherwise. Together with one preceding good position
it costs at least $\sigma$ times its charge. At the low endpoint use
the initial row instead of a preceding position. Indeed for $\sigma=1$
after $j$ marks the two columns have valuations at least $j,j+1$.
The initial estimates are $0,2$, and multiplying by the next marked matrix
gives at least $j+1,j+2$. For $\sigma\ge2$ the product of any matrix
with a following mark costs at least $\sigma$, using the right column
of the former and the first row of the latter. Pair marks from the right
and include the preceding position for an odd leftover. The initial row
times a mark also costs $\sigma$. These groupings are disjoint for distinct
runs. In particular the sum $Q$ of lower charges (a count distinct from $Q(x)$) is at most $v$ on survival.

\begin{lemma}[Local tests with guards]\label{dig:guard}
Suppose a pattern used in $W$ has at least ten good positions on each
side. Its product including two good positions on the left and one
on the right costs at least $t$. When $t<M$ its quotient by $p^t$
reduces to a matrix with nonzero upper left entry and zero right column.
The right column before division costs at least $M$.
For $\sigma=1$ the same assertions hold for an adjacent pair,
with $t\ge2$.
\end{lemma}
\begin{proof}
First omit the extra left guard. The upper left entry of the remaining
product is unchanged by redistribution. A changed positive right column
can matter here only if the subsequent digit is zero, in which case the
only possible subsequent zero inside the product is the last position,
whose first column is $e_1$. A zero left neighbor has unchanged first
row. The stabilization theorem of \cite{III} replaces the actual heights
by those starting at eight modulo $p^M$. In signed rows the diagonal
normalizations $E_i(x)=\operatorname{diag}(1,1-\kappa p^i x)$
of \cite{III}, with $\kappa=0$ in homogeneous rows and $3,4,4$ for
$s_7,s_{10},s_{18}$ respectively, are the identity at this precision and the same
diagonal sign conjugates every factor, commuting with $C$. In the ramified
row the comparison has precision at least $2i$ from height $i$ onward.
The omitted tail changes every argument by a multiple of $p^6$,
which suffices by Taylor integrality. Thus the actual upper left entry
agrees with $F_{11}$ modulo $p^M$.

After the left neighbor and marks all entries cost at least $\sigma$
by the run bound, and at least two for a pair when $\sigma=1$.
The final right neighbor raises the right-column bound to $\sigma+k\ge M$.
Multiplication on the left by the extra guard gives, modulo $p^M$,
the outer product of its first column with $(F_{11},0)$, since the
other term costs at least $k+\sigma$. Its upper left multiplier
is a unit. This proves the lemma.
\end{proof}

In particular $a$ is positive. For $\sigma=1$ we have
$a=g^{-2}\#\{(j,u)\in\mathcal Z\times\mathcal G:L_j(u)\ne0\}$.
For $\sigma=e\ge2$, a pair of marks has exact cost $e$.
At the first mark $j$ of the pair the determinant has valuation $e$
by $\det B_{i,j}(x)=c^{p^ij}x^e/(j+x)^e$ at an argument of order one.
The product of diagonal entries has valuation at least $2e$.
Hence the upper right entry costs exactly $e$, and the lower left entry
at the second mark is a unit since adjacent scalar values cannot both
vanish modulo $p$ by invertibility of the ordinary recurrence steps.
Only the path through this upper right and lower left can have cost $e$
in the guarded upper left entry. For $\sigma=2<e=3$ choose a mark
of minimum cost. Its upper left entry divided by $p^2$ reduces to a
nonzero polynomial of degree at most two in the next digit by the
low-jet estimates of \cite{III}. There are at least three good digits
($0,p-1$ and either $1$ or $2$), and the right columns cost three.
This gives a singleton of exact cost two.

For disjoint guarded patterns separated by good positions with disjoint
digit windows, if every $t<M$, the full valuation is exactly the sum of
the $t$ for the series or a good scalar top. Indeed the normalized
matrices, including remaining good positions, all have zero right
column and nonzero upper left entry modulo $p$. For a marked scalar top
the valuation gains at least one. More precisely, for $\sigma\ge2$
if the total excess over $\sigma$ per pattern is $j<\sigma$, the final
normalized row has second entry divisible by $p^{\sigma-j}$ by the
right-column bound on the last pattern or last good position.
The upper terminal entry at a marked scalar top costs at least $\sigma$
by the same upper left digit estimate at argument zero. Hence the marked
top cannot survive with budget $\sigma$ times the number of patterns
plus $r<\sigma$.

\subsection{Counting crowded and costly configurations}

For the spacing argument use the integer $R=20$, distinct from the
recurrence polynomial $R(x)$. Group consecutive marks into one component whenever their
distance in positions is at most $R$, taking transitive closure. Each
component has charge given by its constituent runs. A component is a
boundary component if a mark lies in the first or last $R$ lower
positions. Write $n$ for the number of components and put
\[
 d=v-Q,\qquad c_0=Q-n,\qquad f=\#\{\text{boundary components}\}.
\]
There are at most two boundary components and none can touch both ends
once $s>2R(v+1)$, as there are at most $2v$ marks.
An ordinary component has charge one and is away from both boundaries.
It is one of the patterns used in $W$. Its guard and test windows are
disjoint from all other ordinary windows and from the positions needed for
the run bounds on other components. Let $u$ be the number of ordinary
components. The remaining components have total charge at most $2c_0+f$,
since $q\le2(q-1)$ for $q\ge2$. Thus $v-u\le d+2c_0+f$.

Let $\widehat W$ include also the capped patterns at $t\ge2\sigma$,
with exponent $t-\sigma$, and write
$S(u,L)=\sum_{j=0}^L[z^j]\widehat W(z)^u$.
Survival requires the ordinary components to have total excess at most
$L=r+\sigma d$. By Lemma~\ref{dig:guard} this restriction includes
possible cancellations within an ordinary block. For a constant $C$
depending only on the row and prime, the count for $d,c_0,f$ is bounded by
\begin{equation}\label{dig:bound}
 (p-1)g^s\binom{s}{n-f}
 \frac{(v+1)^{c_0}}{c_0!}\, C^{c_0+f}
 \max_{u}S(u,r+\sigma d),
\end{equation}
where the maximum uses the feasible range just described.
For $n>0$ the ordered positive charges have
$\binom{Q-1}{c_0}$ choices, bounded by the factor preceding $C$.
At charge $q$ an exceptional component has at most $2q$ marks,
successive distances at most $R$, and at most $C^q$ choices of shape
and normalized digit weight. Boundary components have at most two
choices of side and at most $R$ choices of distance from that end.
The other first positions have at most $\binom{s}{n-f}$ choices.
These bounds apply before summing ordinary shapes. In fact for fixed
positions only admissible shapes need be counted, and their digit windows
are disjoint, so dropping the shape restrictions yields the coefficient
sum displayed. Unreserved good digits have normalized weight one.
The empty case has $Q=n=f=0$ and the same bound directly.

To see the uniformity explicitly set $w=v+1$. For some constant $C$
and $d\ge0$ we have
\[
 \frac{S(u,r+\sigma d)}{C_h}
 \le C^{d+c_0+f+1}\frac{w^{\sigma d}}{d!}.
\]
Indeed remove up to $\sigma d$ positive-excess sites until the remaining
excess is at most $r$. Replacing their weights by $a$ gives a contribution
bounded by $a^{u-v} C_h$, by adding $v-u$ sites of zero excess.
Each possible removed site has bounded relative weight, hence the extra
factor is at most $\sum_{j\le\sigma d}(Cw)^j/j!$. Enlarging $C$ to at
least $2\sigma$ makes the sum at most twice its last term, since $d\le v$.
Absorb the power of $a$ using the bound on $v-u$. Also
\[
 \binom{s}{n-f}\big/\binom{s}{v}
 \le(2w/s)^{d+c_0+f}\qquad(s\ge2v).
\]
Consequently the contribution relative to $D_h(s)$ is at most
\begin{equation}\label{dig:maj}
 C\frac{(Cw^{\sigma+1}/s)^d}{d!}
 \frac{(Cw^2/s)^{c_0}}{c_0!}(Cw/s)^f .
\end{equation}
The term $d=c_0=f=0$ consists of $v$ ordinary components.
Only excess at most $r$ is allowed. The guard lemma and terminal analysis
give exactly $T$ allowed tops. For each ordered choice of shapes the
number of placements lies between $\binom{s-2R-(R+1)v}{v}$ and
$\binom{s}{v}$, by reserving both ends and sufficient separation.
Their ratio is $1+O_R(w^2/s)$ for $w^2/s$ sufficiently small, by
multiplying the $v$ factor ratios. Summing the weights gives $C_h$.
Summation of \eqref{dig:maj} for all other terms proves the first assertion
of Theorem~\ref{dig:main}. In particular the constants agree with
the fixed-precision constants of \cite{III} by uniqueness of a leading
coefficient.

\subsection{The boundary profiles}

Assume $v\to\infty$ and $v^{\sigma+1}/s\to\lambda<\infty$.
The two factorials in \eqref{dig:maj} give a summable majorant in
$d,c_0$, so it suffices to evaluate fixed indices. Boundary components
contribute a vanishing proportion. For $\sigma\ge2$ the same holds
if $c_0>0$. For $c_0=f=0$ there are $v-d$ ordinary components, with
placement count asymptotic to $\binom{s}{v-d}$ because $v^2/s\to0$.

Suppose first $b_1>0$. For fixed $L=r+\sigma d$ the dominant choices
use $L$ sites of excess one and all other sites of excess zero.
Their weight is $a^{v-d}\binom{v-d}{L}(b_1/a)^L$.
All other choices have at most $L-1$ positive sites, of total weight
$O_{p,L}(a^{v-d} v^{L-1})$ when $L>0$. This also bounds any possible
uncertainty from capped patterns. The dominant choices use the whole
budget and have precisely $T$ surviving tops. Comparing with $d=0$
and using $\binom{s}{v-d}/\binom{s}{v}\sim(v/s)^d$ gives the stated
summand. When $b_1=0$ and $d>0$, at most $\lfloor L/2\rfloor<\sigma d$
positive sites can occur. Since $C_h\ge a^v$, the contribution then
tends to zero. The $d=0$ term tends to one in either case.

For $\sigma=1$ a charge is just the number of marks. At fixed $c_0$,
any component of charge at least three leaves at most $c_0-1$ components
of charge greater than one. Their locations among components have only
$O_{c_0}(v^{c_0-1})$ choices, so the bound \eqref{dig:maj} for these
terms gains $O_{c_0}(1/v)$ by replacing the count of ordered charges.
Thus there are $c_0$ doubletons and $u=v-d-2c_0$ singletons to consider.
A doubleton at distance one has weight $J$ at exact cost two.
For distance $2,\ldots,R$ its weight at exact cost two is $a^2$.
Indeed a good position separates the marks. After the first mark and
this next good position the right column costs at least three.
The upper left entry divided by $p$ reduces to a unit times the first
affine test, and intervening good matrices preserve this property.
At the second mark the incoming right column costs at least three,
so the second affine test is necessary and sufficient for exact cost
two. The final good position makes the right column cost at least four.
As in Lemma~\ref{dig:guard}, an extra left guard makes the entire
product cost at least three if either test fails, and otherwise gives
a normalized matrix with nonzero upper left and zero right column.
The two mark-neighbor tests occupy disjoint sites. Summing the
distance weights gives $J_R=J+(R-1)a^2$.

Only $d$ singleton excesses of one together with doubletons of exact
cost two contribute in the limit. Indeed any doubleton failure, larger
singleton excess or unused budget leaves at most $d-1$ positive
singletons, losing a factor $O_d(1/v)$ for $d>0$ against the bound
with $d$ choices of sites. For $d=0$ the tests are exact already.
For $n=v-d-c_0$ components with fixed ordered internal distances
$\nu_i$ at the doubletons, the placement count is
\[
 \binom{s-2R-R(n-1)-\sum_i\nu_i}{n}.
\]
This follows by subtracting each preceding span and its required
$R$ unused positions from every start. Divided by $\binom{s}{n}$
the count tends to $\exp(-R\lambda)$. Indeed the logarithm is
$-Rn^2/s+O_{R,c_0}(n/s+n^3/s^2)$ by expanding the factor ratios.
There are $\binom{n}{c_0}$ choices of doubleton locations.
The remaining weight is
$J_R^{c_0} a^u\binom{u}{d}(b_1/a)^d$, with $T$ choices at the top.
Thus the limit contribution is
\[
 e^{-R\lambda}
 \frac{(\lambda b_1/a^2)^d}{d!}
 \frac{(\lambda J_R/a^2)^{c_0}}{c_0!}.
\]
Summing gives the exponential in the theorem.

Finally for $(\eta)$ at five the terminal lower entry costs at least
$2(b+s)$ by ramified stabilization. This exceeds $h$ in the asserted
ranges for large $s$. The four terminal upper entries agree modulo $25$
with $A(1),\ldots,A(4)$ by scalar vertical precision. The recurrence
gives exact valuation one at digits $1,2$ and at least two at $3,4$.
For each of the first two fixed tops apply the preceding proof at
precision $h-1$ with terminal vector $e_1$, using the actual higher digit
in the lower arguments. Every interior test is unchanged and there is
one choice of top. For each remaining top the upper bound at precision
$h-2$ suffices, with zero count if $h=2$. Its ratio to the first
normalization is $O_p((v+1)/s)$ by \eqref{dig:maj} and the ratio of the
two consecutive binomial coefficients. This completes the proof of
Theorem~\ref{dig:main}.

\subsection{Two nonconstant profiles}

For $(\eta)$ at five one finds directly
\[
 (A(1),\ldots,A(4))=(5,35,275,2275),\qquad
 (U'_1(0),\ldots,U'_4(0))=(6,57,515,9305/2).
\]
Indeed starting with derivatives zero at indices $-1,0$, the differentiated
recurrence for $D_n=U'_n(0)$ is
\[
 (n+1)^3D_{n+1}=Q'(n)A(n)+Q(n)D_n-375n^2 A(n-1)
 -125n^3D_{n-1}-3(n+1)^2A(n+1),
\]
where $Q(x)=(2x+1)(11x(x+1)+5)$. All good neighbors are zero.
Scalar vertical precision three gives singleton costs $1,1,2,2$.
At a pair $(j,k)$ the upper right route costs at least three, so cost two
is equivalent to $L_j(k)L_k(0)\ne0$. The four affine tests are
$1+Y,2+2Y,0,0$. This selects exactly $j,k\in\{1,2\}$, and therefore
\[
 a=b_1=2,\qquad J=4,\qquad N/D_h(s)\longrightarrow e^{\lambda/2},
\]
with the scalar convention of Theorem~\ref{dig:main}.
In particular the uncorrected equivalent already changes at square-root
precision.

Using the finite local counts reported in \cite{III} for
row $\mathrm C$ at $41$, one has $a=1598/40^3$ and $b_1=1638/40^4$.
The critical profile is $\cosh x$ for $r=0$ and $\sinh(x)/x$ for $r=1$,
with $x^2=\lambda b_1^2/a^3$ and the continuous value at zero.
The rerun in \texttt{digital\_checks.py} computes the
blocks from height zero by the polynomial recursion of \cite{III}.
Specifically, for $P_i(x)=(1+x)^e B_{i,1}(x)$ it uses
\[
 P_{i+1}(x)=
 \frac{P_i(px+p-1)\cdots P_i(px)}
      {p^e\prod_{j=1}^{p-1}(px+j)^e}.
\]
The product formula follows by splitting into $p$ consecutive blocks.
For precision $m$ before division by $p^e$ all terms of degree at least
$m$ after substitution vanish modulo $p^m$ because each variable carries
$p$. Increasing the starting precision by $e$ per step compensates for
all divisions. In the quadratic example the upper left entry of $B_{i,20}(pY)$
and the right columns of all $B_{i,j}(pY)$ for $j>0$ have every
coefficient divisible by $p^2$. For each of these entries $Y$ modulo $p^2$ suffices modulo $p^4$.
Every other contributing entry is multiplied by a cost-two factor
and needs only $Y$ modulo $p$. Thus one good digit below and two above
the mark suffice. Of $40^3$ such assignments, $62320,1638,42$
have respective costs $2,3,\ge4$. Adding the pair weight $1/40^2$
at cost two gives the constants above.

Both profiles for the quadratic example exceed one for $\lambda>0$. Thus the unchanged leading term cannot
in general extend through the scale $h\asymp s^{1/3}$ in the singular
quadratic case. This result leaves the existence of a cubic prime with
$\sigma=3$ undecided.
\section{Scope and outstanding problems}
For the triangular example posed at the outset, the missing quartic
coefficient is recovered as soon as the original matrix is known.
The recovery of an entire weight branch goes further. It uses the
specified character and a second operation on that matrix. At a
good pair the latter operation is the frame inversion. At a
coalescence the rational denominator gives an alternative route.
In neither case is the input tail being treated as a list of
moments.

The analytic existence, shift and reflection identities are inputs
from the works cited above. The frame inversion also uses the
Laurent normalization of \cite{VI}. The reconstruction in the
meromorphic field is exact. When all degrees of the entry are
available, the four-translate algorithm can be much smaller than
the elimination for a single class.

For $(\eta,5)$ the analytic input fails in this basis. For
$(\mathrm D,5)$ Theorem~\ref{co:dproj} determines the projective radius. Theorem~\ref{co:dsharp} gives radius one for the two individual entries in the coordinate $z=5y$. For $p=2,3$
no analytic classification is asserted. The growing-precision
law gives the first transition and does not cover arbitrary
growth. Existence of a global cubic cost three, unbounded branching
for row C at 41 and exact zeros in the ramified problem remain
separate questions. The calculations of this paper stop at a criterion for
the quintic equality. \cite{VIII}, Theorem A, proves that identity
by transporting the two Appell columns. \cite{VIII,IX}
give finite spanning expressions at each order. Minimal period
bases, a classification of further exceptional primes and the
projective moment question at all integral primes remain
separate problems.

The modified factors of Proposition~\ref{replace} are constructed
using the cyclotomic measure, so they are not an independent proof
of the original period identities.

\section{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{Files and replay.}
In \nolinkurl{software/VII/}, run \texttt{python verify.py cpu.raw}
to read the $1\,565\,924$ archived residues, regenerate the prime
indices, check the $25$ block digests in \nolinkurl{raw_index.csv}
and compare the seven recorded device blocks. The file
\nolinkurl{tree.cpp} regenerates the stream using GMP.
The programs \nolinkurl{coalescence_checks.py},
\nolinkurl{digital_checks.py}, \nolinkurl{moments_check.py}
and \nolinkurl{fifth_checks.py} separate the local and counting
tests. The auxiliary-prime experiment \texttt{python observe.py --cpu}
concerns the observation matrix. The recurrence calculation below
is in \nolinkurl{software/R2/d5_check.py}.

\paragraph{A check using only the recurrence at five.}
The program \texttt{d5\_check.py} recovers the decisive
coefficient of Theorem~\ref{co:dproj} by a separate calculation.
Use $(h,N)=(2,8),(3,7)$, set $d=5^h$, and take the $2N$ rows
indexed by $1\le k\le 2N$ of the matrix
\[
 C_{k,(j,e)}=k^j u_{dk-e},\qquad
       1\le j\le N,\quad e=0,1.
\]
Compute the sequence by the integer recurrence, checking each
division. The matrix is invertible over the rationals in both
cases. Apply $C^{-1}$ to $(u_{5dk}-u_{dk})_k$ and divide the
two coordinates at index $j$ by $(5d)^j$. If the largest
denominator valuation in these two inverse rows is $l_j$,
the resulting precision in each coordinate is at least
\[
 (h+1)(N+1-j)-\lfloor(N+22)/16\rfloor-l_j .
\]
Indeed Theorem~\ref{co:double} bounds every omitted term, and
the weakest bound occurs at order $N+1$. For $j=1,\ldots,5$
the losses are $3,5,6,6,5$ and $4,6,6,5,5$ respectively.
Both runs recover integral coefficients below order five and
$5[z^5](A_*,B)\equiv(4,3)\bmod 5$. The convergence proof for
the individual entries uses the cubic moments independently
of this check.

\paragraph{Additional finite tests.} The accompanying files use integer and rational arithmetic.
The supplementary checks are independent of the general proofs.
For the four-translate test take $y=1$ and work modulo $1000000007$.
Use the numerator matrices $(t+1)^e L(t)$, replacing the right
inverse by its adjugate. This multiplies each observation by a
nonzero scalar: the factors in the products at the sampled positive
integers have nonzero determinants modulo this prime, as also implied
for the required source products by direct inspection at $1,2,3$.
The CUDA kernel propagates two columns, whereas the host advances
one row backwards. All $72464$ entries agreed for $4529$ analytic
pairs through $p=2003$ and none of the four by four determinants
vanished. This test uses no $p$-adic approximation.

The test kernel in Section~\ref{inverse} gave $9090$ forward and
$9090$ inverse agreements using independent logarithmic telescoping.
The shifted character checks at conductors three and twelve supplied
$2538$ comparisons. These checks cover the averaging and inversion
algebra, without a numerical reconstruction of a general eigenframe.
The inhomogeneous calculation verified both columns through index
$247$. For $p=5,7,11,13,17,19$ the quintic defect $20\alpha+9M_5$
vanished modulo $p^4$.

For the triangular quartic test of \cite{II} we reran its rational
product tree through $25000000$. The test evaluates
$\sum_{j\le\lfloor p/3\rfloor}j^{-4}\bmod p$ for each $p\ge7$.
At adjacent endpoints store the exact numerator and denominator
of the intervening rational sum. Joining two intervals uses
$(u,v),(x,y)\mapsto(uy+vx,vy)$. Carry the sum to the left
endpoint down the tree modulo each child product of primes,
adding the left interval before descending right. All denominators
are units at each descendant where they are used, since their
indices are smaller than that prime. This proves the leaf rule.
The $1565924$ residues had zeros only at $185641,1646149$.
All 25 ordered block digests matched the earlier PrimeLabCUDA
index. Seven fresh guarded CUDA windows covering $444250$
primes also matched by digest. They covered $[7,2000000]$ and
$[20000001,25000000]$. A conflicting GPU process invalidated one
attempt, which was discarded and repeated. The archive extends
farther than our independent rerun. No new frontier of priority
is claimed. The tests used the NVIDIA GeForce RTX 3050 6GB Laptop
GPU and separate CPU arithmetic. See the source package for the
input ranges and receipts.

\clearpage
\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. Independent human review and formal
verification remain outstanding. The comparisons with earlier work
are selective.

\clearpage
\section*{Guide to the results}
Rigidity precedes any choice of character. The frame needs separation of the roots. When they coalesce, the denominator construction and the direct radius calculations have distinct roles.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{simple}, \ref{sep}\\[3pt]
Theorem B & \ref{volk}, \ref{inv}\\[3pt]
Theorem C & \ref{conduct}, \ref{jet}\\[3pt]
Theorem D & \ref{assembly}, \ref{replace}\\[3pt]
Theorem E & \ref{co:double}, \ref{co:dproj}, \ref{co:dsharp}, \ref{co:constantD}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Rigidity from a single class of degrees & \ref{orbit}, \ref{four}, \ref{simple}, \ref{sep}\\[3pt]
Inverting the frame & \ref{volk}, \ref{inv}\\[3pt]
Conductors, jets and the forward expansion & \ref{conduct}, \ref{jet}, \ref{assembly}, \ref{replace}\\[3pt]
The fifths and their moments & \ref{fifth:pull}, \ref{fifth:mom}, \ref{fifth:comp}\\[3pt]
Coalescence and projective radii & \ref{co:main}, \ref{co:digit}, \ref{co:projective}, \ref{co:double}, \ref{co:dproj}, \ref{co:dsharp}, \ref{co:constantD}\\[3pt]
Digit transitions and the precision guard & \ref{dig:main}, \ref{dig:guard}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}